\documentclass[11pt,leqno,a4paper]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[top=23.5mm,bottom=23.5mm,left=24mm,right=24mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[hidelinks,pdfencoding=auto,bookmarksdepth=2,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sums and products in the shifted primes},pdfauthor={Zhaochen Pei}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{lemma*}{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\sumstar}{\sideset{}{^{*}}\sum}
\newcommand{\FourierWeight}[1]{\Lambda_{\mathrm{Fourier}}^{(#1)}}
\allowdisplaybreaks[2]
\AddToHook{cmd/normalsize/after}{%
  \setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{5pt plus 2pt minus 2pt}}
\title[Sums and products in the shifted primes]{Sums and products in the shifted primes}
\author{Zhaochen Pei}
\date{}

\begin{document}

\begin{abstract}
We prove that there are infinitely many pairs of integers $1<x<y$ for
which $x+1$, $y+1$, $x+y+1$ and $xy+1$ are prime. For any fixed
$k\geqslant1$ we may require in addition that $y+jx+1$ be prime for
$2\leqslant j\leqslant k$. For arbitrarily large $N$ we obtain $N^{2-o(1)}$
such pairs with $x,y=N^{1+o(1)}$.

Averaging over factorizations of $xy$ leads to a bilinear sum
with the prime weight at $ah+1$, where $a$ has one prime factor in each of several
prescribed intervals. We estimate this sum with an arbitrary bounded
coefficient of $a$. We also determine the optimal dependence on the
side lengths in a generalized von Neumann inequality on a rectangle.
Under a power saving in a Gowers norm estimate for the primes we
obtain a lower bound when $y/x=N^{\varepsilon+o(1)}$ and allow some
of the coefficients of the linear forms to grow as a power of $N$.
\end{abstract}

\maketitle

\begingroup
\small
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}

Let $\PP$ denote the set of primes and put $\PP-1=\{p-1:p\in\PP\}$.
Richter and Ter\"av\"ainen~\cite[Theorem~1.3 and Corollary~1.4]{RT}
proved that for any fixed $k\geqslant1$ there exist arbitrarily large
distinct integers $x,y$ such that
\begin{equation*}
 \{x,x+y,\ldots,x+ky,xy\}\subseteq\PP-1.
\end{equation*}
Can one also require that $y\in\PP-1$?

Even if we omit the terms $x+jy$, the question has a consequence
for the Liouville function $\lambda_{\rm L}$, as observed in
\cite[Proposition~1.2]{RT}. Indeed,
\begin{equation*}
 \lambda_{\rm L}(x)\lambda_{\rm L}(y)\lambda_{\rm L}(xy)=1.
\end{equation*}
Thus at least one of $x,y,xy$ has Liouville function equal to $1$.
If all three belong to $\PP-1$ and $\min(x,y)$ tends to infinity,
we obtain infinitely many primes $p$ for which $\lambda_{\rm L}(p-1)=1$.
Hughes~\cite[Corollary~10]{Hu} gives the stronger estimate
$\sum_{p\leqslant X}\lambda_{\rm L}(p-1)=o(\pi(X))$.

We answer the question affirmatively. We interchange $x$ and $y$
so that $x$ is the common difference.

\begin{theorem}\label{thm:exist}
For every fixed integer $k\geqslant1$ there are infinitely many pairs
$1<x<y$ of integers, with $x\to\infty$, for which
\begin{equation}\label{eq:exist}
 \{x,y,y+x,y+2x,\ldots,y+kx,xy\}\subseteq\PP-1.
\end{equation}
In particular $x+1,y+1,x+y+1,xy+1$ can all be prime.
\end{theorem}

We give a quantitative form of Theorem~\ref{thm:exist}. Put
$\lambda=\log N$ and
\begin{equation*}
 \mathcal L_h(x,y)=
 \{x,y,x+y,xy\}\cup\{jx+hy:2\leqslant j\leqslant k\}.
\end{equation*}
Given $H\geqslant1$, we call $h$ admissible if $h=1$ or if $h$ is a
power of two in $[2k,H]$. Thus $h$ has no odd prime factor and
the forms $x+y,2x+hy,\ldots,kx+hy$ have distinct directions.
For $k=1$ the set $\mathcal L_h(x,y)$ is independent of $h$.

\begin{theorem}\label{thm:main}
For each $k\geqslant1$ there exists $\kappa_k>0$ with the following
property. Let $0<\kappa<\kappa_k$ and put
\begin{equation*}
 H=\exp(\lambda^\kappa),\qquad M=\lfloor N/H\rfloor,\qquad
 V=\exp(2\lambda^{3\kappa/5}).
\end{equation*}
For arbitrarily large integers $N$ and every admissible $h$ there are
$\gg_{k,\kappa}MN/(\log N)^{k+3}$ distinct ordered pairs of integers
$x,y$ satisfying
\begin{equation}\label{eq:main}
 M<x\leqslant MV,\qquad N<y\leqslant NV,\qquad
 \mathcal L_h(x,y)\subseteq\PP-1.
\end{equation}
The same $N$ works for all admissible $h$.
\end{theorem}

Since $V=H^{o(1)}$, we have $x/y\leqslant V/H=o(1)$ and
$x,y=N^{1+o(1)}$. Taking $h=1$ gives Theorem~\ref{thm:exist}.
The lower bound counts pairs in \eqref{eq:main}. The pairs may
depend on $h$.

\subsection{A conditional result for shorter intervals}

In estimating the mixed forms we apply Cauchy's inequality to a
sum over divisors. This gives two copies of each of the $k$ mixed
forms and a weight in each of the two variables. On a rectangle of
sides $M,N$ the estimate in Lemma~\ref{lem:rect} bounds the cost
of replacing one mixed weight in terms of its $U^{2k+1}$ norm.
For $k=1$ and ambient interval of length $N^{1+o(1)}$ the loss is
\begin{equation*}
 (N/M)^{1/4}N^{o(1)}.
\end{equation*}
For the parameters of Theorem~\ref{thm:main} the more precise bound
in Section~\ref{sec:additive} is $\exp(O_k(\lambda^\kappa))$.
Leng's estimate~\cite[Theorem~7]{Leng} suffices in this case.
If $M=\lfloor N^{1-\varepsilon}\rfloor$, the loss for $k=1$ is
$N^{\varepsilon/4+o(1)}$. This leads us to the following hypothesis.

Write $e(t)=\exp(2\pi it)$, $\Lambda_0(n)=(\log n)1_{\PP}(n)$
and let $\Lambda$ be the von Mangoldt function. Put
\begin{equation*}
 s=2k+1,\qquad 0<v\leqslant\min\{1/(1000k),1/(4\cdot2^s)\},\qquad R=X^v.
\end{equation*}
For a primitive character $\chi$ of conductor $q\leqslant R$ let
\begin{equation*}
 c_r(n)=\sumstar_{a\bmod r} e(an/r),\qquad
 F_{\chi,R}(n)=\frac{q}{\varphi(q)}\chi(n)
   \sum_{\substack{r\leqslant R/q\\ (r,q)=1}}\frac{\mu(r)c_r(n)}{\varphi(r)}.
\end{equation*}
Here the asterisk denotes summation over reduced residues. For $q=1$
we write $M_R=F_{1,R}$. Let $\mathcal Z_\chi$ consist of the zeros
$\rho$ of $L(z,\overline\chi)$ with $\Re\rho\geqslant17/20$ and
$|\Im\rho|\leqslant X^{4v}$, counted with multiplicity. With the notation
of~\cite{PG}, put
\begin{equation*}
 \FourierWeight{v}(n)=1_{[X^{9/10},X]}(n)
 \left(M_R(n)-\sum_{q\leqslant R}\sumstar_{\chi\bmod q}
     \sum_{\rho\in\mathcal Z_\chi} n^{\rho-1}F_{\chi,R}(n)\right).
\end{equation*}
The sum over characters is restricted to primitive characters,
including the trivial character of conductor one.

Let $G=\F_p$ with $100(s+1)X<p<200(s+1)X$ and extend functions
on $[1,X]$ by zero to $G$. We assume for Theorem~\ref{thm:power}
that there is a fixed $\sigma=\sigma(s,v)>0$ such that
\begin{equation}\label{eq:pg}
 \|\Lambda_0-\FourierWeight{v}\|_{U^s(G)}\ll_{s,v}X^{-\sigma}
\end{equation}
for all sufficiently large $X$. A bound with exponent
$-\sigma_0+o(1)$ as in~\cite[Theorem~1.1(i)]{PG} gives
\eqref{eq:pg} for every fixed $0<\sigma<\sigma_0$.

\begin{theorem}\label{thm:power}
Assume \eqref{eq:pg}. Set $\theta_s=(s-1)/2^s$. Let $\varepsilon>0$
and $\delta\geqslant0$ be fixed and satisfy
\begin{equation}\label{eq:mix-range}
 \varepsilon+2\delta<1/100,\qquad
 \eta=(1+\delta)\sigma-\theta_s(\varepsilon+2\delta)>0.
\end{equation}
Put $M=\lfloor N^{1-\varepsilon}\rfloor$, $H=N^\delta$ and
$V=\exp(2\lambda^{1/10})$. Along the same sequence of integers $N$
as in Theorem~\ref{thm:main}, for each admissible $h$ the number of
pairs in \eqref{eq:main} is $\gg_{k,v,\varepsilon,\delta}
MN/(\log N)^{k+3}$.
\end{theorem}

In particular, for $k=1$ and $\delta=0$ we may take
$0<\varepsilon<\min\{1/100,4\sigma(3,v)\}$.
Only Theorem~\ref{thm:power} requires \eqref{eq:pg}.

\subsection{The bilinear sum}

Following Richter and Ter\"av\"ainen~\cite{RT}, we average over
factorizations of a fixed product. For $d\mid D$ write
\begin{equation*}
 x=\Delta(D/d)m,\qquad y=\Delta dn,\qquad xy=\Delta^2Dmn,
 \qquad \Delta=(k+3)!.
\end{equation*}
The weight $\Lambda_0(1+xy)$ is independent of $d$. We may therefore
remove it by Cauchy's inequality in $m,n$. In the proof we first replace the weights on the mixed forms by
sieve weights. For the remaining prime conditions a second application
of Cauchy's inequality gives two divisors $d_1,d_2$. When $D$ is
squarefree, writing $u=(d_1,d_2)$ we have
\begin{equation*}
 d_1=au,\quad d_2=bu,\quad D=abuv_0,\quad H'=\Delta un.
\end{equation*}
The four weights from the two coordinates are then
\begin{equation*}
 \Lambda_0(1+\Delta bv_0m)\Lambda_0(1+\Delta av_0m)
 \Lambda_0(1+aH')\Lambda_0(1+bH').
\end{equation*}
Fix $b,v_0,m$. To replace the third factor by a sieve weight, we
have to estimate sums of the form
\begin{equation}\label{eq:introbil}
 \sum_{\substack{a\in\mathcal A,\ H'\geqslant1\\ X<aH'+1\leqslant2X}}
 \xi(a)\gamma(H')(\Lambda_0-C_w)(aH'+1),
\end{equation}
where $C_w(n)=\prod_{p\leqslant w}\big(\frac p{p-1}1_{p\nmid n}\big)$
and $a$ has one prime factor in each of several prescribed intervals.
In particular $\xi(a)$ contains the factor $\Lambda_0(1+\Delta av_0m)$.
We divide by a power of $\log N$ to make $\xi$ bounded by one.

Hughes~\cite[Theorem~12]{Hu} estimates such sums for a wider range
of intervals and fixed nonzero shifts, with
$\xi(a)=\prod_{p\mid a}\xi(p)$. The weight on $H'$ is arbitrary.
The prime condition on $1+\Delta av_0m$ prevents us from making
this factorization of $\xi$. In Corollary~\ref{cor:bilinear} we
allow any $|\xi(a)|\leqslant1$.

For the rational arcs we take a high moment of the Dirichlet
polynomial with coefficients $\xi(a)$. On the complementary arcs
we use the determinant method of L\"u, Wang and Wu~\cite{LWW}
in the form developed by Hughes~\cite{Hu}. The determinant
construction goes back to~\cite[Sections~3--4]{PD}. For related
work on the binary Chowla problem see Lichtman~\cite{Lichtman}.
After fixing the primes common to two lists, the matrix in
\eqref{eq:fixedD} has row and column factors
$\overline{\xi(b)}$ and $\xi(a)$. Each acts by a diagonal
operator of norm at most one.

In connection with representations of positive rationals by three
elements of $\PP+1$, Fan~\cite[(2.1)]{Fan} proposes a related
estimate for $aH'-1$ with an arbitrary bounded coefficient of $a$.
The moment argument and the separation of the two coefficients
also occur in~\cite[(4.12) and p.~19]{Fan}. At scale $X$ the first
prime interval in~\cite{Fan} has lower endpoint at least
$\exp((\log X)^{1/200})$. For Theorem~\ref{thm:main} we need the
shift $+1$ and intervals starting at $\exp((\log N)^{\kappa/5})$,
where $\kappa$ can be arbitrarily small. We give the proof in this
range.

Sections~\ref{ti:section}--\ref{sec:det} give the estimate for
\eqref{eq:introbil}. In Section~\ref{sec:scales} we choose the
sequence of $N$ and estimate the errors in arithmetic progressions.
We treat the mixed forms in Section~\ref{sec:additive} and the
weight on $y+1$ in Section~\ref{sec:finish}, where we complete
the proof. In Section~\ref{sec:obstruct} we discuss the sharpness
of the rectangular estimate.

\subsection{Notation}

We write $m\sim M$ for $M<m\leqslant2M$ and use counting measure in
sums and probability measure in averages and $L^r$ norms on finite
sets, unless otherwise indicated. Intervals in sums denote integer
intervals. For a finite abelian group $G$ we use
\begin{equation*}
 \|F\|_{U^s(G)}^{2^s}
 =\E_{t,h_1,\ldots,h_s\in G}
   \prod_{\omega\in\{0,1\}^s}\mathcal C^{|\omega|}F(t+\omega\cdot h),
\end{equation*}
where $\mathcal C$ denotes complex conjugation. With the above choice
of $p$, every cube in $[1,X]$ lifts to an integer cube by taking the
differences from its initial vertex. Thus for $F$ supported on $[1,X]$
we have
\begin{equation*}
 \|F\|_{U^s(G)}=\|1_{[1,X]}\|_{U^s(G)}\|F\|_{U^s[X]},
 \qquad \|1_{[1,X]}\|_{U^s(G)}\asymp_s1.
\end{equation*}
Implied constants may depend on fixed parameters, including
$0<\alpha\leqslant1/50$ and the indices of the prime intervals, and
are uniform in the coefficients under consideration.

\section{A conductor projection for the prime weight}\label{ti:section}

Writing $n=ah+1$, we have $ah=n-1$. Following
Hughes~\cite[Section~3]{Hu}, we reduce \eqref{eq:introbil} to a
Type II estimate. Here we only need a restriction on the size of $a$.

Fix $0<\alpha\leqslant 1/50$ and let $N\leqslant X\leqslant N^2$, $\lambda=\log N$.
For
$\mathcal A\subseteq [\exp(\lambda^{\alpha/2}),X^{1/100}]\cap\mathbb N$
and $|\xi|,|\gamma|\leqslant1$, write
\begin{equation*}
 F(r)=\sum_{\substack{ah=r\\a\in\mathcal A}}\xi(a)\gamma(h).
\end{equation*}
Thus $|F(r)|\leqslant\tau(r)$. In particular, we may take for $\mathcal A$
the products of one prime from each of a fixed positive number of
the intervals
$(\exp(16^{j-1}\lambda^\alpha),\exp(2\cdot16^{j-1}\lambda^\alpha)]$
with fixed indices $j$. Put $Z=\exp(\lambda^{9/10})$ and write
\begin{equation*}
 P(u)=\prod_{p\leqslant u}p,\qquad R_u(n)=1_{(n,P(u))=1},\qquad
 c_u=\prod_{p\leqslant u}(1-1/p)^{-1},\qquad C_u(n)=c_uR_u(n).
\end{equation*}

\begin{proposition}\label{ti:reduction}
Let $A>0$ be fixed. Suppose that
\begin{equation}\label{ti:typeii}
 \left|\sum_{m\in I}\sum_{K<k\leqslant 2K}
 \mu(m)R_Z(m)m^{it}\beta_k F(mk-1)\right|\ll_A X\lambda^{-A-6}
\end{equation}
holds uniformly for $M,K\geqslant X^{1/6}$, $X/4\leqslant MK\leqslant 2X$, intervals
$I\subseteq(M,2M]$, $|t|\leqslant X$ and $|\beta_k|\leqslant\lambda^2 R_Z(k)$.
Then for any fixed $B\geqslant4A+100$ and $w=\lambda^B$, we have
\begin{equation}\label{ti:goal}
 \sum_{X<n\leqslant2X}\big(\Lambda_0(n)-C_w(n)\big)F(n-1)
 \ll_{A,B}X\lambda^{-A}.
\end{equation}
The implied constant may also depend on that in \eqref{ti:typeii}.
\end{proposition}

Here and below the implied constants and the lower bound for $N$
may depend on $\alpha$. For the above products of primes,
Theorem~\ref{thm:typeii} with $A$ replaced by $A+6$ gives
\eqref{ti:typeii} uniformly in $\xi,\gamma$, provided the number of
intervals is sufficiently large in terms of $A$.

\subsection{Vaughan's identity}
Since $Z<X$, the difference between $\Lambda_0(n)$ and
$\Lambda(n)R_Z(n)$ on $(X,2X]$ is supported on higher prime powers.
Their total contribution to \eqref{ti:goal} is $O(X^{1/2+o(1)})$.
Let $U=X^{1/5}$. Splitting $\Lambda=\mu*\log$ at $d=U$ and writing
$\log=1*\Lambda$ for $d>U$, we obtain for $n>U$
\begin{align}
 \Lambda(n)R_Z(n)
 &=R_Z(n)\sum_{\substack{d\mid n\\ d\leqslant U}}
        \mu(d)R_Z(d)\log(n/d)\notag\\
 &\quad-R_Z(n)\sum_{\substack{d\ell\mid n\\d,\ell\leqslant U}}
        \mu(d)\Lambda(\ell)R_Z(d\ell)\label{ti:vaughan}\\
 &\quad+\sum_{\substack{mk=n\\m,k>U}}
        \mu(m)R_Z(m)b(k)R_Z(k),\notag
\end{align}
where $b(k)=\sum_{\ell\mid k,\,\ell>U}\Lambda(\ell)$. Indeed, for
$\ell\mid n$ with $\ell\leqslant U$ we have $\sum_{d\mid n/\ell}\mu(d)=0$,
which gives the second term.

To apply \eqref{ti:typeii} to the last term we separate the condition
$X<mk\leqslant2X$. We shall use the same argument below. For
$u_1<u_2$ half-integers with $u_1,u_2\asymp X$ and $l\asymp X$ an
integer, Fourier inversion gives
\begin{equation}\label{ti:cutoff}
 1_{u_1<l\leqslant u_2}
 =\int_{-T}^{T}l^{it}\frac{u_1^{-it}-u_2^{-it}}{2\pi it}\,dt
 +O\left(\sum_{i=1}^2\frac1{T|\log(l/u_i)|}\right).
\end{equation}
The error follows by integration by parts. The kernel is
$O(\min\{1,|t|^{-1}\})$.

Divide $m,k$ into dyadic intervals, keeping the restrictions $m,k>U$.
On each contributing block $M,K>U/2\geqslant X^{1/6}$ and
$X/4\leqslant MK\leqslant2X$. Apply \eqref{ti:cutoff} with $l=mk$, $T=X$,
moving the endpoints to half-integers without changing the sum.
For $|mk-X|\leqslant X^{1/2}$ or $|mk-2X|\leqslant X^{1/2}$ we bound the
difference between the indicator and the integral by $O(\lambda)$.
Elsewhere the error is $O(X^{-1/2})$. As $b(k)\leqslant\log k$ and
$|F(mk-1)|\leqslant\tau(mk-1)$, the total error is $O(X^{1/2+o(1)})$.
The integral over the whole block is now estimated by
\eqref{ti:typeii} with $\beta_k=1_{k>U}R_Z(k)b(k)k^{it}$.
The $O(\lambda^2)$ blocks and the integral of the absolute value of
the kernel cost $O(\lambda^3)$ in all. Hence the last term of
\eqref{ti:vaughan} contributes $O_A(X\lambda^{-A-2})$.

It remains to calculate the contribution of
\begin{equation}\label{ti:basic}
 R_u(n)\sum_{\substack{y\mid n\\y\leqslant U^2}} b_yR_Z(y),
 \qquad u\in\{Z,w\},\quad |b_y|\leqslant2\lambda,
\end{equation}
possibly multiplied by $\log n$. For the first term of
\eqref{ti:vaughan} we write $\log(n/d)=\log n-\log d$. For the
second we take $y=d\ell$ and use $\sum_{\ell\mid y}\Lambda(\ell)=\log y$.
The choice $u=w$, $b_1=c_w$ and $b_y=0$ for $y>1$ gives $C_w(n)$.

\subsection{The contribution of the large conductors}
Expanding $R_u(n)$ in \eqref{ti:basic} leads to the condition
$ey\mid n$, where $e\mid P(u)$ and $(y,P(Z))=1$. Write $r=n-1$.
If we expand $1_{ey\mid r+1}$ in Dirichlet characters, then every
conductor less than $Z$ divides $e$. This allows us to sum over $y$
once the contribution of the large conductors has been estimated.

Let $R=\lambda^{A+20}$, so that $R<w<Z$ for $N$ sufficiently large.
For $q\geqslant1$ put
\begin{equation*}
 D_R(q;r)=\frac{1_{(r,q)=1}}{\varphi(q)}
   \sum_{\substack{v\mid q\\v\leqslant R}}\sumstar_{\chi\bmod v}\chi(-r),
\end{equation*}
where the star denotes primitive characters, including the character
of conductor one. By orthogonality $D_q(q;r)=1_{q\mid r+1}$.

\begin{lemma}\label{ti:large}
Uniformly for intervals $J\subseteq[X-1,2X-1]$ we have
\begin{equation}\label{ti:largeeq}
 \sum_{q\leqslant X^{9/20}}\left|
   \sum_{r\in J} F(r)\big(1_{q\mid r+1}-D_R(q;r)\big)\right|
 \ll_A X\lambda^5/R.
\end{equation}
\end{lemma}
\begin{proof}
Write $q=sv$, where $v>R$ is the conductor. The character induced
by $\chi\bmod v$ takes the value $\chi(r)1_{(r,s)=1}$ at $r$, even
when $(s,v)>1$. Since $\varphi(sv)\geqslant\varphi(s)\varphi(v)$, the left
hand side of \eqref{ti:largeeq} is at most
\begin{equation*}
 \sum_{s\leqslant X^{9/20}/R}\frac1{\varphi(s)}
 \sum_{R<v\leqslant X^{9/20}/s}\frac1{\varphi(v)}
 \sumstar_{\chi\bmod v}
 \left|\sum_{\substack{ah\in J,\ a\in\mathcal A\\ (ah,s)=1}}
       \xi(a)\gamma(h)\chi(a)\chi(h)\right|.
\end{equation*}
Fix $s$ and split $v,a$ into dyadic intervals $v\asymp V$, $a\asymp Y$.
Then $h\asymp X/Y$. Apply \eqref{ti:cutoff} to $ah\in J$ with $T=X^4$.
Since $|\log(ah/u_i)|\gg X^{-1}$, the error is $O(X^{-3})$ for
each pair. There are $O(X\lambda)$ pairs in all the blocks for $a$,
and $\sumstar_{\chi\bmod v}1\leqslant\varphi(v)$. Thus the total error is
$O(X^{-3}X\lambda X^{9/20}\lambda)=o(1)$.

For fixed $t$, the two sums over $a,h$ have coefficients bounded
by one, since $(ah,s)=1$ separates into $(a,s)=(h,s)=1$.
Using $1/\varphi(v)\ll V^{-1}v/\varphi(v)$, Cauchy's inequality and
the multiplicative large sieve~\cite[Section~7.5]{IK}, we see that
the sum over $v\asymp V$ and primitive characters is
\begin{equation*}
 \ll\frac1V\big((Y+V^2)Y\big)^{1/2}
            \big((X/Y+V^2)X/Y\big)^{1/2}
 \ll X\big(V^{-1}+Y^{-1/2}\big)\ll_A X/R.
\end{equation*}
Here $V^2\ll X^{9/10}\ll X/Y$, $V\gg R$ and
$Y\gg\exp(\lambda^{\alpha/2})$. Summing over the two dyadic
parameters and $s$, and integrating in $t$, gives \eqref{ti:largeeq}
since $\sum_{s\leqslant X}1/\varphi(s)\ll\lambda$.
\end{proof}

\subsection{The contribution of the small conductors}
Write $H_u(r)=\sum_{e\mid P(u)}\mu(e)D_R(e;r)$. We claim that in the
sum against $F(n-1)$ over $X<n\leqslant2X$ we may replace \eqref{ti:basic} by
\begin{equation}\label{ti:separate}
 H_u(n-1)\sum_{y\leqslant U^2}\frac{b_yR_Z(y)}y
\end{equation}
with an error $O_A(X\lambda^{-A-2})$, also when both expressions are
multiplied by $\log n$.

To apply Lemma~\ref{ti:large}, we truncate the expansion of $R_u(n)$
at $j=\lfloor\log X/(100\log Z)\rfloor\asymp\lambda^{1/10}$ prime
factors. By the Bonferroni inequalities the error is bounded by
$L(n)=\sum_{e\mid(n,P(u)),\,\omega(e)=j+1}1$. For any fixed $D>0$,
\begin{equation*}
 \frac1X\sum_{X<n\leqslant2X}L(n)
 \leqslant\frac2{(j+1)!}\left(\sum_{p\leqslant Z}\frac1p\right)^{j+1}
 \ll_D\lambda^{-D}.
\end{equation*}
The remaining factors are $O(\lambda^2\tau(n)\tau(n-1))$. Since
$L(n)\leqslant\tau(n)$, Cauchy's inequality gives
\begin{equation*}
 \sum_{X<n\leqslant2X}L(n)\tau(n)\tau(n-1)
 \leqslant\left(\sum_{X<n\leqslant2X}L(n)\right)^{1/2}
    \left(\sum_{X<n\leqslant2X}\tau(n)^3\tau(n-1)^2\right)^{1/2}.
\end{equation*}
A further application of Cauchy's inequality and the usual estimates
for the moments of $\tau$ bound the last sum by $O(X\lambda^{O(1)})$.

We now have $q=ey\leqslant Z^jU^2\leqslant X^{41/100}$. Moreover $q$ determines
$e$ and $y$ uniquely, since the prime factors of $e$ are at most $Z$
and those of $y$ exceed $Z$. By \eqref{ti:largeeq} we can replace
$1_{ey\mid n}$ by $D_R(ey;n-1)$ at a cost $O_A(X\lambda^7/R)$,
using partial summation when the factor $\log n$ occurs. As $R<Z$,
\begin{equation}\label{ti:factor}
 D_R(ey;r)=D_R(e;r)\frac{1_{(y,r)=1}}{\varphi(y)}.
\end{equation}
The bound $|D_R(e;r)|\leqslant R^2/\varphi(e)$ allows us to extend the
sum over $e$ to all divisors of $P(u)$. Indeed the tail is
$\ll_D\lambda^{-D}$ for every fixed $D>0$ by the same factorial
estimate with $1/(p-1)$ in place of $1/p$. Also
$|H_u(r)|\leqslant R^2c_u\ll R^2\lambda$.
For $r\asymp X$ and $R_Z(y)=1$, $y\leqslant U^2$, we have
$y/\varphi(y)=1+O(\lambda/Z)$ and
\begin{equation*}
 \sum_{\substack{y\leqslant U^2\\ (y,r)>1}}\frac{R_Z(y)}y
 \ll\lambda\sum_{\substack{p\mid r\\p>Z}}\frac1p\ll\lambda^2/Z.
\end{equation*}
It follows that
\begin{equation*}
 \sum_{y\leqslant U^2} b_yR_Z(y)\frac{1_{(y,r)=1}}{\varphi(y)}
 =\sum_{y\leqslant U^2}\frac{b_yR_Z(y)}y+O(\lambda^3/Z),
\end{equation*}
which proves the claim.

\subsection{Proof of Proposition~\ref{ti:reduction}}
By \eqref{ti:separate} the first two terms in \eqref{ti:vaughan}
give, up to the above errors,
\begin{equation}\label{ti:main}
 H_Z(n-1)\left((\log n)S_0-S_1
   -S_0\sum_{\ell\leqslant U}\frac{\Lambda(\ell)R_Z(\ell)}\ell\right).
\end{equation}
Here we have written
\begin{equation*}
 S_j=\sum_{d\leqslant U}\frac{\mu(d)R_Z(d)(\log d)^j}d
 \qquad(j=0,1),
\end{equation*}
with $(\log d)^0=1$. The corresponding expression for $C_w(n)$
is $c_wH_w(n-1)$.

Let $P^+(d)$ and $P^-(d)$ denote the largest and smallest prime factors
of $d$, with $P^+(1)=1$ and $P^-(1)=\infty$. Since
$\mu R_Z=\mu*1_{P^+(\cdot)\leqslant Z}$, we have
\begin{equation*}
 S_j=\sum_{\substack{v\leqslant U\\P^+(v)\leqslant Z}}\frac1v
      \sum_{a\leqslant U/v}\frac{\mu(a)(\log(av))^j}a.
\end{equation*}
For $v\leqslant\sqrt U$ we use the prime number theorem in the form
\begin{equation*}
 \sum_{a\leqslant T}\frac{\mu(a)}a\ll_D(\log T)^{-D},\qquad
 \sum_{a\leqslant T}\frac{\mu(a)\log a}a=-1+O_D((\log T)^{-D})
\end{equation*}
with $T=U/v$ and $D$ arbitrarily large. In $S_1$ the term involving
$\log v$ is estimated by the first bound. For $\sqrt U<v\leqslant U$ the
inner sum is $O(\lambda^2)$, and
\begin{equation*}
 \sum_{\substack{v>\sqrt U\\P^+(v)\leqslant Z}}\frac1v
 \leqslant U^{-1/(4\log Z)}
      \prod_{p\leqslant Z}(1-p^{-1+1/(2\log Z)})^{-1}
 \ll U^{-1/(4\log Z)}\lambda^{O(1)}.
\end{equation*}
Since $\sum_{P^+(v)\leqslant Z}1/v=c_Z$, it follows that
$S_0\ll_D\lambda^{-D}$ and $S_1=-c_Z+O_D(\lambda^{-D})$ for every
fixed $D>0$. Hence \eqref{ti:main} is $c_ZH_Z(n-1)+O_D(\lambda^{-D})$.

Finally, as $R<w$, the primes $w<p\leqslant Z$ can be separated in $H_Z$
as in \eqref{ti:factor}. Thus
\begin{equation*}
 c_ZH_Z(r)=c_wH_w(r)
 \prod_{\substack{w<p\leqslant Z\\p\nmid r}}\left(1-\frac1{(p-1)^2}\right)
 \prod_{\substack{w<p\leqslant Z\\p\mid r}}\frac p{p-1}.
\end{equation*}
The product of the two factors is $1+O(\lambda/w)$ for $r\asymp X$,
as $r$ has $O(\lambda)$ prime factors. Therefore
$|c_ZH_Z(r)-c_wH_w(r)|\ll R^2\lambda^3/w$. In view of
$\sum_{r\leqslant2X}|F(r)|\ll X\lambda$ and $B\geqslant4A+100$, this proves
\eqref{ti:goal}.\qed

\section{The rational arcs for the determinant}\label{ma:section}

On applying Cauchy's inequality in $h$ to the sum in
\eqref{ti:typeii}, we are led to the equation
\begin{equation*}
 \frac{mk-1}{a}=\frac{rs-1}{b},\qquad\text{or equivalently}\qquad
 bmk-ars=b-a.
\end{equation*}
When $(a,b)=1$ the equation on the right implies $a\mid mk-1$
and $b\mid rs-1$. We estimate the contribution from the neighbourhoods
of rationals with small denominators, following Hughes
\cite[Sections~8--9]{Hu}. Since $\xi(a)$ may depend on all the
prime factors of $a$, we shall estimate a high moment of the
Dirichlet polynomial formed with the products $a$.

Let $N\leqslant X\leqslant N^2$, $\lambda=\log N$, $Z=\exp(\lambda^{9/10})$
and $0<\alpha\leqslant1/50$. Fix $t\geqslant1$ distinct
positive integers $i$ and take one prime from each of the bands
\begin{equation*}
 \exp(16^{i-1}\lambda^\alpha)<p\leqslant\exp(2\cdot16^{i-1}\lambda^\alpha).
\end{equation*}
Let $\mathcal A$ be the set of their products. Whenever
$\mathcal A\cap[Y,4Y]\ne\varnothing$, we have
$\log Y\asymp\lambda^\alpha$. In particular, $Y$ and all the prime
factors of the elements of $\mathcal A$ exceed any fixed power of
$\lambda$ for $N$ sufficiently large.

Let $M,K\geqslant X^{1/6}$ and write $R=MK\asymp X$ in this section.
For an interval $I\subseteq(M,2M]$ and $|v|\leqslant X$, put
\begin{equation*}
 \alpha_m=1_I(m)\mu(m)1_{P^-(m)>Z}m^{iv}.
\end{equation*}
Suppose that $|\beta_k|\leqslant\lambda^C$ and that $\beta_k$ is supported
on $K<k\leqslant2K$ with $P^-(k)>Z$.

\begin{lemma}\label{ma:estimate}
Let $\psi$ be smooth and supported on $[1,4]$ and let $\chi_0$ be
smooth and compactly supported on $\mathbb R$. For fixed $B>0$, put
\begin{equation*}
 \mathfrak M=\bigcup_{q\leqslant\lambda^B}\ \sideset{}{^{*}}\bigcup_{h\bmod q}
 \{\theta\in\mathbb R/\mathbb Z:\|\theta-h/q\|\leqslant 2\lambda^B/Y\}.
\end{equation*}
Write $\mathcal D=bmk-ars$. Then for every $A>0$ and $|\xi|\leqslant1$,
\begin{align*}
 \bigg|\sum_{a,b\in\mathcal A}\sum_{m,k,r,s}
 &\xi(a)\overline{\xi(b)}\psi(a/Y)\psi(b/Y)
  \alpha_m\beta_k\overline{\alpha_r\beta_s}\,
  \chi_0(\mathcal D/Y)\\
 &\hspace{13mm}\cdot\int_{\mathfrak M}
       e\big(\theta(\mathcal D-b+a)\big)\,d\theta\bigg|
       \ll XY\lambda^{-A}.
\end{align*}
The implied constant may depend on $A,B,C,\alpha$, the bands
and the two smooth functions.
\end{lemma}

\subsection{The integral on a rational arc}
We may suppose that $\mathcal A\cap[Y,4Y]\ne\varnothing$.
The arcs are then disjoint for $N$ sufficiently large. Write
$\theta=h/q+\omega/Y$ with $|\omega|\leqslant2\lambda^B$. All six variables
are coprime to $q$. Expanding
$e(h(\mathcal D-b+a)/q)$ in characters on the product of six copies
of $(\mathbb Z/q\mathbb Z)^\times$ gives at most $q^6$ terms, each
with coefficient of modulus at most one. We include
$e(\omega(a-b)/Y)$ and the two factors $\psi$ in the coefficients
of $a$ and $b$.

It remains to separate the variables in
$\chi_0(\mathcal D/Y)e(\omega\mathcal D/Y)$. Put
\begin{equation*}
 U=\frac{bmk}{YR},\qquad V=\frac{ars}{YR},\qquad
 z=\log V,\qquad w=R\log(U/V).
\end{equation*}
Since $1\leqslant U,V\leqslant16$ and $R(U-V)=\mathcal D/Y\ll1$ on the
support, we have $z,w\ll1$. Take $\phi$ smooth and compactly
supported on $(0,\infty)$, equal to one on $[1,16]$, and write
\begin{equation*}
 \Phi(z,w)=\phi(U)\phi(V)\chi_0(R(U-V))e(\omega R(U-V)).
\end{equation*}
The support of $\Phi$ lies in a fixed rectangle. As
$R(U-V)=Re^z(e^{w/R}-1)$, each partial derivative of total order
$j$ is $O_j(D^j)$ with $D=1+\lambda^B$. By Fourier inversion in
$z,w$ and a change of variable in the second integral, we obtain
\begin{equation}\label{ma:inversion}
 \Phi(z,w)=\frac1R\int_{\mathbb R^2}
      H(s,u/R)U^{iu}V^{i(s-u)}\,du\,ds,
\end{equation}
where $s$ here denotes a Fourier variable. By integration by parts,
\begin{equation*}
 |H(s,u/R)|\ll(1+|s|/D)^{-12}(1+|u|/(RD))^{-12}
 \ll(1+|s|/D)^{-6}W(u)W(s-u),
\end{equation*}
where $W(u)=(1+|u|/(RD))^{-3}$.

For characters $\chi_1,\chi_2\bmod q$ and $|c_b|\leqslant1$, write
\begin{equation*}
 P(u)=\frac1Y\sum_{b\in\mathcal A\cap[Y,4Y]}c_b b^{iu},\quad
 F(u)=\frac1M\sum_m\alpha_m\chi_1(m)m^{iu},\quad
 G(u)=\frac1K\sum_k\beta_k\chi_2(k)k^{iu}.
\end{equation*}
Here $P,F,G$ denote Dirichlet polynomials only in this section.
We also allow the coefficient sequences to be conjugated.
Inserting \eqref{ma:inversion}, we see that for fixed $\omega$ and
fixed characters the sum over the six variables is bounded by
\begin{equation*}
 \ll Y^2R\int_{\mathbb R^2}|H(s,u/R)|
  |(PFG)(u)|\,|(\widetilde P\widetilde F\widetilde G)(s-u)|\,du\,ds,
\end{equation*}
where the polynomials with tildes arise from $a,r,s$ in the original
sum. Indeed, the two triples of variables give a factor $(YMK)^2$,
and \eqref{ma:inversion} gives $1/R$. The factors $\|\psi\|_\infty$
are absorbed in the implied constant.

By Cauchy's inequality in $u$, it suffices to prove that for every
fixed $A'>0$,
\begin{equation}\label{ma:target}
 \int_{\mathbb R}W(u)^2|P(u)F(u)G(u)|^2\,du\ll_{A'}\lambda^{-A'}.
\end{equation}
In fact the integral in $s$ then costs $O(D)$, and the total length
of the arcs is $O(\lambda^{3B}/Y)$. Hence the left hand side of
Lemma~\ref{ma:estimate} is
\begin{equation*}
 \ll Y^2R\cdot D\lambda^{-A'}\cdot\lambda^{6B}
             \cdot\frac{\lambda^{3B}}Y\ll XY\lambda^{-A}
\end{equation*}
on taking $A'>A+10B+2$.

\subsection{Large values of the short polynomial}
The contribution of $|u|>X^2$ to \eqref{ma:target} is
$O(X^{-4}\lambda^{6B+2C})$ by the trivial bounds. Since the
coefficients of $FG$ are bounded by $\lambda^C\tau(n)/R$ and vanish
for $n>4R$, the mean value theorem for Dirichlet polynomials
\cite[Section~9.2]{IK} gives
\begin{equation*}
 \int_{-T}^T|F(u)G(u)|^2\,du\ll(1+T/R)\lambda^{2C+3}.
\end{equation*}
Let $J_0>0$ be sufficiently large in terms of $A',B,C$ and put
$E=\{u\in[-X^2,X^2]:|P(u)|>\lambda^{-J_0}\}$. Applying the last
estimate for $|u|\leqslant RD$ and then on dyadic intervals beyond $RD$,
we obtain
\begin{equation*}
 \int_{[-X^2,X^2]\setminus E}W(u)^2|P(u)F(u)G(u)|^2\,du
 \ll D\lambda^{2C+3-2J_0}\ll\lambda^{-A'}.
\end{equation*}

We first show that
\begin{equation}\label{ma:thin}
 |E|\leqslant X^{o(1)}.
\end{equation}
Choose $j=\lfloor2\log X/\log(4Y)\rfloor$, so that
$(4Y)^j\leqslant X^2<(4Y)^{j+1}$. Write $P(u)^j=\sum_n d_j(n)n^{iu}$.
Let $r_j(n)$ be the number of ordered representations
$n=b_1\cdots b_j$ with $b_i\in\mathcal A\cap[Y,4Y]$. In each band
the $j$ primes, counted with multiplicity, are determined by $n$.
There are at most $j!$ ways of assigning them to the $j$ factors.
Once this is done in each of the $t$ bands the tuple is determined.
It follows that
\begin{equation*}
 \sum_n|d_j(n)|^2\leqslant Y^{-2j}\sum_n r_j(n)^2
 \leqslant Y^{-2j}(j!)^t|\mathcal A\cap[Y,4Y]|^j\leqslant(j!)^t(4/Y)^j.
\end{equation*}
Applying the mean value theorem to $P^j$ gives
\begin{equation*}
 |E|\leqslant\lambda^{2jJ_0}\int_{-X^2}^{X^2}|P(u)|^{2j}\,du
 \ll\lambda^{2jJ_0}\big(X^2+(4Y)^j\big)(j!)^t(4/Y)^j.
\end{equation*}
The logarithm of the last expression is
$O_{t,J_0}(\log Y+j\log\lambda)=o(\lambda)$ since
$j\ll\lambda^{1-\alpha}$. This proves \eqref{ma:thin} for arbitrary
coefficients $|c_b|\leqslant1$.

\subsection{The mean square on the exceptional set}
We claim that for any measurable $E\subseteq[-X^2,X^2]$ satisfying
\eqref{ma:thin},
\begin{equation}\label{ma:schur}
 \int_E|G(u)|^2\,du\ll\lambda^{2C+1}.
\end{equation}
Consider the operator $b\mapsto K^{-1}\sum_{K<k\leqslant2K} b_k k^{iu}$
from the space with squared norm $K^{-1}\sum_k|b_k|^2$ to $L^2(E)$.
Composing this operator with its adjoint gives the kernel
$K^{-1}\sum_{K<k\leqslant2K} k^{i(u-u')}$. We shall show that, uniformly
for $|w|\leqslant2X^2$,
\begin{equation}\label{ma:gram}
 \frac1K\left|\sum_{K<k\leqslant2K}k^{iw}\right|
 \ll(1+|w|)^{-1}+K^{-c}
\end{equation}
for some absolute $c>0$. The absolute row and column integrals are
then $O(\log X+|E|K^{-c})=O(\lambda)$, since $K\geqslant X^{1/6}$.
Taking $b_k=\beta_k\chi_2(k)$, we obtain \eqref{ma:schur} by
Schur's test.

For $|w|\leqslant K^{1/3}$ compare the sum in \eqref{ma:gram} with the
integral, with error $O((1+|w|)/K)$ after division by $K$. For
$K^{1/3}<|w|<K$ the second derivative test \cite[Section~8.3]{IK}
gives $O(|w|^{1/2}/K+|w|^{-1/2})$.
It remains to consider $K\leqslant|w|\leqslant2X^2$. Put
\begin{equation*}
 r=2+\lfloor\log|w|/\log K\rfloor,\qquad
 H=\lfloor K^{1/(4r)}\rfloor,\qquad f(x)=\frac{w}{2\pi}\log x.
\end{equation*}
Then $3\leqslant r\leqslant15$ and $K^{-2}\leqslant|w|K^{-r}\leqslant K^{-1}$.
Writing $\Delta_h f(x)=f(x+h)-f(x)$ here, $r-2$ applications of
van der Corput's inequality and Cauchy's inequality give
\begin{align*}
 \left|\frac1K\sum_{K<k\leqslant2K}e(f(k))\right|^{2^{r-2}}
 &\ll_r\frac1H+\frac1{H^{r-2}}\sum_{1\leqslant h_1,\ldots,h_{r-2}\leqslant H}
 \left|\frac1K\sum_{K<k\leqslant2K-\sum_i h_i}
 e(\Delta_{h_1}\cdots\Delta_{h_{r-2}}f(k))\right|.
\end{align*}
The proportion of tuples with some $h_i<\sqrt H$ is $O_r(H^{-1/2})$.
For the remaining tuples, $f^{(r)}$ has constant sign and modulus
$\asymp_r|w|K^{-r}$ on $[K,2K]$. By repeated integration the second
derivative of the differenced phase has modulus comparable to
\begin{equation*}
 \rho=|w|K^{-r}\prod_i h_i,\qquad K^{-2}\sqrt H\leqslant\rho\leqslant K^{-3/4}.
\end{equation*}
The inner normalized sum is therefore
$O_r(\sqrt\rho+K^{-1}\rho^{-1/2})\ll_r K^{-3/8}+H^{-1/4}$.
This proves \eqref{ma:gram}.

\subsection{The estimate for the M\"obius sum}
In view of \eqref{ma:schur} and $P(u)\ll1$, it remains to prove that
for any fixed $F_0>0$,
\begin{equation}\label{ma:mob}
 \max_{|u|\leqslant X^2}|F(u)|\ll_{B,F_0}\lambda^{-F_0}.
\end{equation}
For $\Re s>1$ we have
\begin{equation}\label{ma:series}
 \sum_{P^-(m)>Z}\frac{\mu(m)\chi(m)}{m^s}
 =\frac1{L(s,\chi)}\prod_{p\leqslant Z}(1-\chi(p)p^{-s})^{-1}.
\end{equation}
We take $\delta=1/\log Z=\lambda^{-9/10}$. For $\Re s\geqslant1-\delta$
the logarithm of the modulus of the product is bounded above by
$\sum_{p\leqslant Z}p^{-1+\delta}+O(1)\ll\log\lambda$, since $p^\delta\leqslant e$.

To bound $1/L(s,\chi)$, put $\rho=\lambda^{-4/5}$. For
$q\leqslant\lambda^B$ the region $\Re s\geqslant1-3\rho$, $|\Im s|\leqslant4X^3$
is free of zeros of $L(s,\chi)$ for $N$ sufficiently large. Indeed,
for $|\Im s|\geqslant10$ the denominator in the Vinogradov--Korobov
zero-free region \cite[Theorem~1.1]{Khale} is
$O_B(\log\lambda+\lambda^{2/3}(\log\lambda)^{1/3})=o(\rho^{-1})$
in this range. For $q=1,2$ we use the corresponding region for
$\zeta(s)$. At bounded height we use the classical zero-free region
and Siegel's theorem~\cite[Chapter~5]{IK}. Taking the exponent
$1/(2\max\{B,1\})$ in Siegel's theorem gives
$1-\beta\gg_B\lambda^{-1/2}>3\rho$ for a possible exceptional zero.
The implied constant may be ineffective.

Put $H_\chi(s)=L(s,\chi)((s-1)/(s+1))^{1_{\chi\ {\rm principal}}}$.
For $|t|\leqslant3X^3$ consider the discs centred at $1+\delta+it$.
On the disc of radius $2\rho$, we have $|H_\chi|\leqslant X^{O_B(1)}$
by partial summation after subtracting the mean of the periodic
coefficients. On the disc of radius $\delta/2$ the Euler product
gives a branch of $\log H_\chi$ with $|\log H_\chi|\ll\log\lambda$.
Continuing this branch to the larger disc and applying the
Borel--Carath\'eodory theorem, we obtain $|\log H_\chi|\ll_B\lambda$
on the disc of radius $\rho$. Applying the three-circles theorem
to $\log H_\chi$ at radii $\delta/2,2\delta,\rho$, we obtain
\begin{equation*}
 \max_{|s-(1+\delta+it)|\leqslant2\delta}|\log H_\chi(s)|
 \ll_B (\log\lambda)^{1-\eta}\lambda^\eta\ll_B\log\lambda,
 \qquad \eta=\frac{\log4}{\log(2\rho/\delta)}\ll\frac1{\log\lambda}.
\end{equation*}
Thus the series in \eqref{ma:series} continues analytically to
$\Re s\geqslant1-\delta$, $|\Im s|\leqslant3X^3$ with bound $\lambda^{O_B(1)}$,
using absolute convergence for $\Re s>1+\delta$.

Apply Perron's formula at half-integer endpoints $y\in[M-1,2M+1]$
with abscissa $1+1/\log M$ and height $X^3$, replacing $s$ in
\eqref{ma:series} by $s-i(u+v)$ and taking $\chi=\chi_1$.
The truncation error is $O(M\lambda^2/X^3)$. Indeed the kernel
$\min\{1,(X^3|\log(y/m)|)^{-1}\}$ gives
$O(M/(X^3|m-y|))$ for $y/2<m<2y$, and the remaining terms contribute
$O(M\log M/X^3)$ by absolute convergence. Moving the contour to
$\Re s=1-\delta$, the horizontal integrals are
$O(M\lambda^{O_B(1)}/X^3)$ and the vertical integral is
$O(M^{1-\delta}\lambda^{O_B(1)})$. As $\delta\log M\gg\lambda^{1/10}$,
this proves \eqref{ma:mob}. The same argument applies to conjugated
coefficients.

Finally, the contribution of $E$ to \eqref{ma:target} is
$\ll\lambda^{2C+1-2F_0}$ by \eqref{ma:schur} and \eqref{ma:mob}.
Taking $2F_0>A'+2C+1$ proves \eqref{ma:target} and hence
Lemma~\ref{ma:estimate}.\qed

\section{A determinant estimate}\label{sec:det}

We prove the Type II estimate required in
Proposition~\ref{ti:reduction}. Let $\mathcal A$ consist of the products
of one prime from each of the $t$ bands in Section~\ref{ma:section}.
Recall that
\begin{equation*}
 F(r)=\sum_{\substack{ah=r\\a\in\mathcal A}}\xi(a)\gamma(h).
\end{equation*}

\begin{theorem}\label{thm:typeii}
Let $\alpha_m,\beta_k,M,K$ be as in Section~\ref{ma:section} with
$C=2$ and $X/4\leqslant MK\leqslant 2X$. Let $A>0$ and let $t\geqslant t_0(A)$ be
fixed. Then
\begin{equation*}
 \sum_{m,k}\alpha_m\beta_k F(mk-1)\ll X\lambda^{-A}
\end{equation*}
uniformly for $|\xi|,|\gamma|\leqslant 1$. The implied constant may depend
on $A,t$, the indices of the bands and $0<\alpha\leqslant 1/50$.
\end{theorem}

We use the averaging over auxiliary primes of Hughes
\cite[Sections~4--8]{Hu}. In particular, the decomposition according
to the independent lines and the estimates for the resulting operators
follow his Lemmas~25--27. See also his Remark~40 for a related
decomposition in the coordinates of the lists. In our case $\xi(a)$
need not factor over the primes dividing $a$. After fixing the primes
common to two lists, we include $\xi(a)$ and
$\overline{\xi(b)}$ in the two test functions in \eqref{eq:fixedD}.

Number the bands in increasing order, so that
$\mathcal P_i=(e^{b_i},e^{2b_i}]\cap\mathbb P$, $1\leqslant i\leqslant t$,
where $b_1\geqslant\lambda^\alpha$, $b_{i+1}\geqslant16b_i$ and
$b_t\ll\lambda^\alpha$. Write
\begin{equation*}
 F_*=\exp(\lambda^\alpha),\qquad
 V_i=\sum_{p\in\mathcal P_i}\frac1p\asymp1,\qquad
 \mathcal V=\prod_{i=1}^t V_i.
\end{equation*}
We suppress the dependence on $\alpha$ and the band indices. Set
\begin{equation}\label{eq:par}
 E=2A+40,\qquad B=E+10,\qquad
 J=\lfloor\lambda^{1/25}\rfloor,\qquad R=\lceil\lambda^{1/10}\rceil ,
\end{equation}
and choose $t_0$ so that $t_0/25>2E+4$. Here and below $R$ denotes
the order of a moment. We use $MK$ in place of the $R$ of
Section~\ref{ma:section}.

\subsection{The determinant}

Let $\psi$ be a smooth real function supported on $[1,4]$ with
$\sum_Y\psi(a/Y)=1$, where $Y$ runs over powers of two.
For $a\in\mathcal A$ and $\psi(a/Y)\ne0$ we have $Y\geqslant F_*/4$,
$\log Y\asymp\lambda^\alpha$ and hence $8Y<Z$ for large $N$.
For a fixed $Y$, Cauchy's inequality in $h$ gives
\begin{align*}
 \left|\sum_{h}\gamma(h)
 \sum_{\substack{a\in\mathcal A,\,m,k\\mk-1=ah}}
 \psi(a/Y)\xi(a)\alpha_m\beta_k\right|^2
 &\ll \frac XY\sum_{a,b\in\mathcal A}\xi(a)\overline{\xi(b)}
           \psi(a/Y)\psi(b/Y)\\
 &\qquad{}\times
 \sum_{(mk-1)/a=(rs-1)/b\in\mathbb N}
       \alpha_m\beta_k\overline{\alpha_r\beta_s}.
\end{align*}
For $l\in\mathcal A\cap[Y,4Y]$ we have
\begin{equation*}
 \sum_{h\ll X/Y}\tau(lh+1)^2
 \leqslant\sum_{h\ll X/Y}\tau_4(lh+1)
 \leqslant 4\sum_{d\ll X^{3/4}}\tau_3(d)
             \left(\frac{C_1X}{Yd}+1\right)
 \ll (X/Y)\lambda^3
\end{equation*}
for an absolute constant $C_1$. Indeed, omitting a largest factor
leaves a divisor $d\ll X^{3/4}$ coprime to $l$. By Cauchy's
inequality the sum over $m,k,r,s$ is thus $\ll(X/Y)\lambda^7$ even
with absolute values inside. There are
$\ll\sum_{F_*\leqslant p\leqslant4Y}(Y/p)^2\ll Y^2/F_*$ pairs with $(a,b)>1$.

For $(a,b)=1$, the equation $b(mk-1)=a(rs-1)$ implies
$a\mid mk-1$ and $b\mid rs-1$. Thus the condition in the inner sum
is just $bmk-ars=b-a$. Let $\chi_0$ be even, real and smooth,
supported on $[-8,8]$ and equal to one on $[-4,4]$. With
$\mathfrak M$ as in Lemma~\ref{ma:estimate} put
\begin{equation*}
 K(j;a,b)=\chi_0(j/Y)
 \left(1_{j=b-a}-\int_{\mathfrak M}e(\theta(j-b+a))\,d\theta\right).
\end{equation*}
The integral is $\ll\lambda^{3B}/Y$. For fixed $a,b$ and $l=mk\ll X$
there are $O(1)$ integers $l'=rs$ with $|bl-al'|\leqslant8Y$, and conversely.
Consequently
\begin{equation*}
 \sum_{\substack{l,l'\ll X\\|bl-al'|\leqslant8Y}}\tau(l)\tau(l')
 \ll\sum_{l\ll X}\tau(l)^2\ll X\lambda^3.
\end{equation*}
We may therefore include the pairs with $(a,b)>1$ in the integral
at a cost $\ll XY\lambda^{3B+8}/F_*$ before multiplication by $X/Y$.
Applying Lemma~\ref{ma:estimate} to the resulting sum, it suffices
to prove
\begin{equation}\label{eq:Qminor}
 \sum_{\substack{a,b\in\mathcal A\\ (a,b)=1}}
 \xi(a)\overline{\xi(b)}\psi(a/Y)\psi(b/Y)
 \sum_{m,k,r,s}\alpha_m\beta_k\overline{\alpha_r\beta_s}
 K(bmk-ars;a,b)\ll XY\lambda^{-2A-6}.
\end{equation}
We shall also use the bound $\ll XY\lambda^{3B+8}$ obtained above
on taking absolute values separately in the two terms of $K$.

\subsection{The auxiliary primes}

For a positive integer $D$ we have
\begin{equation*}
 \det\begin{pmatrix}Dbm&Dar\\s&k\end{pmatrix}=D(bmk-ars).
\end{equation*}
We average over $D$ with $J$ prime factors in each band. More
precisely, let $G$ be a list whose $i$th row is an unordered set of
$J+1$ distinct primes in $\mathcal P_i$. We identify $G$ with the
union of its rows and denote the product of its entries by $\Pi G$.
If $G,G'$ have exactly $J$ common primes in each row, write
\begin{equation*}
 D=\prod_{p\in G\cap G'}p,\qquad b=\prod_{p\in G\setminus G'}p,\qquad
 a=\prod_{p\in G'\setminus G}p.
\end{equation*}
Then $\Pi G=Db$, $\Pi G'=Da$ and $(a,b)=1$. Denote the prime
factors of $a,b$ in the $i$th row by $a_i,b_i'$, respectively.

Fix a dyadic interval $D_0\leqslant D<2D_0$. For primitive integer
columns $z,z'$ put
\begin{equation}\label{eq:state}
 K_0((z,G),(z',G'))=
 \frac{\overline{\xi(b)}\xi(a)}{(J+1)^t\mathcal V}
 \frac{D_0}{D}\psi(a/Y)\psi(b/Y)
 K(\det(z,z')/D;a,b)
\end{equation}
if the lists satisfy the preceding conditions, $D\in[D_0,2D_0)$
and $D\mid\det(z,z')$. Set $K_0=0$ otherwise. We have
$|\det(z,z')|\leqslant16D_0Y$ on the support. Also $K_0$ is Hermitian
since $K(-j;b,a)=\overline{K(j;a,b)}$.

Let $\tau$ be a real linear form. Consider any finite set of primitive
vectors $z$ such that $1/16\leqslant\tau(z)\leqslant16$ and
$1/16\leqslant\tau(z')/\tau(z)\leqslant16$ for any two of them. Choose
$w_z\in\mathbb Z^2$ with $\det(z,w_z)=1$ and put
$\rho_z=\tau(w_z)/\tau(z)$. Its residue modulo one is independent
of the choice of $w_z$. If $\det(z,z')=j$, then $z'=hz+jw_z$ with
$h\in\mathbb Z$ and
\begin{equation}\label{eq:strip}
 h+j\rho_z=\frac{\tau(z')}{\tau(z)}.
\end{equation}
In particular there are $O(1)$ possible $z'$ for fixed $z,j$.

Call the product of the primes left after deleting one entry from
each row of $G$ a subproduct of $G$. We say that $(z,G)$ is regular
if the following two conditions hold for $\rho=\rho_z$.
\begin{enumerate}
\item For every subproduct $D\in[D_0,2D_0)$ and $1\leqslant l\leqslant Y^{1/4}$,
\begin{equation*}
 \|lD\rho\|_{\mathbb R/\mathbb Z}>Y^{-2/3}.
\end{equation*}
\item Let $\varnothing\ne I\subseteq\{1,\ldots,t\}$ and $i_*=\max I$.
Form $T$ by choosing one prime independently in each row outside $I$,
with probability $1/(pV_i)$ for $p\in\mathcal P_i$. With probability
at least $1-e^{-b_{i_*}/5}$ we require
\begin{equation}\label{eq:distinct}
 \|(DW-D'W')T\rho\|_{\mathbb R/\mathbb Z}>100e^{-b_{i_*}}
 \qquad(DW\ne D'W')
\end{equation}
simultaneously for all subproducts $D,D'$ of $G$ and all $W,W'$
formed by taking one prime from each band in $I\setminus\{i_*\}$.
The primes in $T,W,W'$ need not belong to $G$. An empty product
equals one.
\end{enumerate}

For each $G$ the exceptional $\rho\in[0,1)$ have measure
$\ll_t F_*^{-1/4}$. Indeed, the first condition excludes a set of
measure $\ll(J+1)^tY^{-5/12}$. For the second there are at most
\begin{equation*}
 (J+1)^t\exp\left(2\sum_{i<i_*}b_i\right)\leqslant e^{b_{i_*}/6}
\end{equation*}
choices for $DW$, since $\sum_{i<i_*}b_i\leqslant b_{i_*}/15$ and
$t\log(J+1)=o(b_1)$. For each fixed $T$ and $DW\ne D'W'$,
multiplication by $(DW-D'W')T$ preserves measure modulo one.
Thus the total measure of failure for fixed $T$ is
$\ll e^{-2b_{i_*}/3}$. Averaging over $T$ and applying Markov's
inequality gives $\ll e^{-7b_{i_*}/15}$ for each $I$, as required.

For later use, the exceptional set is a union of $X^{o(1)}$ intervals.
Both the number of choices and the frequencies in the two conditions
are $\exp(O_t((J+1)\lambda^\alpha))$. Between consecutive endpoints
the probability in the second condition is constant.

\subsection{The independent lines}

For each band prime $p$ let $[z]_p$ denote the line spanned by
$z\bmod p$. Choose the lines $\ell_p\in\mathbb P^1(\F_p)$
independently and uniformly. Write
\begin{equation*}
 \Omega_{z,G}=\{\ell:\ell_p=[z]_p\text{ for all }p\in G\},
 \qquad w(S)=\prod_{p\in S}\frac1{p+1}.
\end{equation*}
Let $A_\ell$ be the restriction of $K_0$ to the regular pairs
$(z,G)$ for which $\ell\in\Omega_{z,G}$, extended by zero on the
remaining rows and columns. Put
\begin{equation*}
 \mathcal N=\prod_{i=1}^t\frac{(J+1)!}{V_i^{J+1}}.
\end{equation*}
As the entries in a row are distinct and unordered, expanding
$\prod_i(\sum_{p\in\mathcal P_i}1/(p+1))^{J+1}$ gives
$\mathcal N\sum_G w(G)\leqslant1$.

\begin{lemma}\label{lem:operator}
For every $z_*$ in the finite set above we have
\begin{equation}\label{eq:stripmoment}
 \mathcal N\sum_G\E_\ell
 \big[(A_\ell A_\ell^*)^R\big]_{(z_*,G),(z_*,G)}
 \leqslant\lambda^{-2RE}
\end{equation}
uniformly in $\tau$ and the set of vectors.
\end{lemma}

Let $\mathsf A u(\ell)=A_\ell u(\ell)$ with
$\|u\|^2=\sum_{z,G}\E_\ell|u_{z,G}(\ell)|^2$.
Since both $\mathsf A$ and $\mathsf A^*$ vanish on the orthogonal
complement of the subspace given by
$u_{z,G}=1_{\Omega_{z,G}}u_{z,G}$, we may work in this subspace.
On $\Omega_{z,G}$ the lines outside $G$ are still independent and
uniform. Denote averaging in $\ell_p$ by $E_p$. Expanding
$\prod_{p\notin G}(E_p+(1-E_p))$ over the band primes gives
\begin{equation*}
 u_{z,G}=1_{\Omega_{z,G}}
 \sum_{S\cap G=\varnothing}u_{z,G,S}(\ell_S),\qquad
 E_p u_{z,G,S}=0\quad(p\in S).
\end{equation*}
The summands are orthogonal, and hence
\begin{equation}\label{eq:anova}
 \|u\|^2=\sum_{z,G,S}w(G\cup S)\sum_{\ell_S}
       |u_{z,G,S}(\ell_S)|^2.
\end{equation}
Indeed, $\Pr(\Omega_{z,G})=w(G)$ and each prescribed value of
$\ell_S$ has conditional probability $w(S)$.

Consider the contribution of $(z',G',S')$ to $(z,G,S)$. For $p\mid D$
we have $[z]_p=[z']_p$ since $D\mid\det(z,z')$ and the vectors are
primitive. Thus on $\Omega_{z,G}$ we have
\begin{equation*}
 1_{\Omega_{z',G'}}=\prod_{i=1}^t1_{\ell_{a_i}=[z']_{a_i}}.
\end{equation*}
Put $I=\{i:b_i'\in S'\}$ and $H=\{i:a_i\in S\}$. The variables
$\ell_{b_i'}$ with $i\in I$ are fixed at $[z]_{b_i'}$. All other
variables of $u_{z',G',S'}$ have mean zero separately and are
independent of the $t$ indicators. It follows that we must have
\begin{equation*}
 S'\setminus\{b_i':i\in I\}=S\setminus\{a_i:i\in H\},
\end{equation*}
with the same line labels on this common set. For $i\notin H$ the
indicator contributes its mean $1/(a_i+1)$. For $i\in H$ we may
keep the indicator and take its mean-zero part after summation.
Thus, before applying the orthogonal projection
$\prod_{p\in S}(1-E_p)$ on each output $(z,G,S)$, the entries are
\begin{equation}\label{eq:blocks}
 K_0((z,G),(z',G'))\prod_{i\notin H}\frac1{a_i+1}
\end{equation}
on regular pairs with the preceding common labels and with
$\ell_{b_i'}=[z]_{b_i'}$ for $i\in I$ and
$\ell_{a_i}=[z']_{a_i}$ for $i\in H$. All other entries are zero.
The projection is a contraction in \eqref{eq:anova}.

Let $P$ project onto the components with $|S|\leqslant tR$. Since
$|S|-|S'|=|H|-|I|$, applying either $\mathsf A$ or $\mathsf A^*$
increases $|S|$ by at most $t$. Now
$v_G=1_{\Omega_{z_*,G}}e_{(z_*,G)}$ has only the component
$S=\varnothing$. If $L_j=\mathsf A^*$ for odd $j$ and
$L_j=\mathsf A$ for even $j$, then
\begin{align*}
 \E_\ell\big[(A_\ell A_\ell^*)^R\big]_{(z_*,G),(z_*,G)}
 &=\|L_R\cdots L_1v_G\|^2\\
 &=\|(PL_RP)\cdots(PL_1P)v_G\|^2
 \leqslant\|P\mathsf A P\|^{2R}w(G).
\end{align*}
The first equality holds since the row $(z_*,G)$ vanishes outside
$\Omega_{z_*,G}$. In view of $\mathcal N\sum_Gw(G)\leqslant1$, it remains
to prove $\|P\mathsf A P\|\leqslant\lambda^{-E}$.

\subsection{The terms preserving the free variables}

Suppose $I=H=\varnothing$. Then $S=S'$ with the same labels.
Fix $S,\ell_S$ and the $J$ common primes of $G,G'$ in each row,
with product $D$. For any squarefree $a$ put
$w_a=\prod_{p\mid a}(p+1)^{-1}$. The weight of \eqref{eq:blocks}
in the bilinear form from \eqref{eq:anova}, including the constant
projections, is
\begin{equation*}
 w(G\cup S)w_a=w(S)w_Dw_bw_a.
\end{equation*}
Putting $\sqrt{w_b}$ and $\sqrt{w_a}$ into the two test functions,
we are left with the matrix
\begin{equation}\label{eq:fixedD}
 \sqrt{w_aw_b}\,\overline{\xi(b)}\xi(a)\psi(a/Y)\psi(b/Y)
 K(\det(z,z')/D;a,b)
\end{equation}
on rows $(z,b)$ and columns $(z',a)$ satisfying the conditions
in \eqref{eq:state}, with both pairs regular and both lists avoiding $S$.

It suffices to bound its norm for counting measure by
$\ll_t\lambda^{1-B}$. Indeed, $D_0/D\leqslant1$, and on applying
Cauchy's inequality over the common lists the weight of the square
on the row side is $w(S)w_Dw_b=w(G\cup S)$. A given row can
arise from at most $(J+1)^t$ deletions. The same holds for columns.
This cancels $(J+1)^{-t}$ in \eqref{eq:state}, and $\mathcal V^{-1}\ll_t1$.

We first allow $(a,b)>1$ in \eqref{eq:fixedD}, retaining $D\mid
\det(z,z')$ and the restrictions on the individual rows and columns.
For fixed $z,b$ the number of additional values
of $a$ is $\ll\sum_{p\mid b}Y/p\ll_t Y/F_*$. For each such $a$,
\eqref{eq:strip} gives $O(1)$ choices of $z'$ in the equality term and $O(Y)$ in the integral term.
Since $\sqrt{w_aw_b}\ll1/Y$, the absolute row sum of the added
entries is $\ll_t (1+\lambda^{3B})/F_*$. The same bound holds
for the column sum and hence for the norm by Schur's test.
For this enlarged matrix the factors $\overline{\xi(b)}$ and
$\xi(a)$ act by diagonal contractions on the rows and columns,
respectively. It therefore suffices to take $\xi=1$.

The condition $D\mid\det(z,z')$ separates the vectors into classes
according to $[z]_p$ for $p\mid D$. Choose a linear form $\tau'$
such that the matrix with rows $\tau,\tau'$ has determinant one.
For $\tau(z)=z_1+\rho z_2$ we can take $\tau'(z)=z_2$. In a given
class divide the values of $\tau'(z)/\tau(z)$ into intervals of
length $D_0Y$. Since
\begin{equation*}
 \frac{\tau'(z')}{\tau(z')}-\frac{\tau'(z)}{\tau(z)}
 =\frac{\det(z,z')}{\tau(z)\tau(z')},
\end{equation*}
each interval meets only $O(1)$ others through nonzero entries.
By Cauchy's inequality it suffices to bound the norm for a fixed
pair of such intervals.

Choose a regular pair in this block with vector $z_0$. Every vector
of the class in the two intervals can be written as
\begin{equation*}
 z=hz_0+lD w_{z_0},\qquad |l|\ll Y,\qquad
 |h+lD\rho_{z_0}|\ll1.
\end{equation*}
The lattice of $(l/Y,h+lD\rho_{z_0})$ has covolume $1/Y$. If
$\gamma$ is the length of a shortest nonzero vector, then
$Y^{-3/4}\ll\gamma\ll Y^{-1/2}$. The upper bound follows from
Minkowski's theorem. For the lower bound use the first regularity
condition when $0<|l|\leqslant Y^{1/4}$, the first coordinate when
$|l|>Y^{1/4}$, and $|h|\geqslant1$ when $l=0$.

Complete a shortest vector to a basis and reduce the parallel component
of the second vector to length at most $\gamma/2$. Its perpendicular
component has length $1/(Y\gamma)$. A lattice point of bounded length
has second coefficient $\ll Y\gamma$ and first coefficient
$\ll\gamma^{-1}+Y\gamma\ll\gamma^{-1}$. The corresponding change
of basis in $(h,l)$ is unimodular. Choosing the orientation, we obtain
an integral matrix $B_D$ with $\det B_D=D$ such that $z=B_Du$, where
\begin{equation}\label{eq:rectangle}
 u\in[-A_1,A_1]\times[-A_2,A_2],\qquad
 A_1\asymp\gamma^{-1},\quad A_2\asymp Y\gamma,\quad
 A_1A_2\asymp Y,\quad Y^{1/5}\leqslant A_i\leqslant Y^{4/5}.
\end{equation}
The same construction with $z_0$ fixed applies simultaneously to
all its neighbours for the given $D$.

We now have $\det(z,z')/D=\det(u,u')$. Absorb
$\sqrt{Yw_b}\psi(b/Y)$ and $\sqrt{Yw_a}\psi(a/Y)$ into the test
functions. Both factors are bounded. Extending the test functions
by zero, we may take $a,b\in\mathbb Z$ and $u,u'$ in the full
rectangle \eqref{eq:rectangle}. For $j=\det(u,u')$ we have
\begin{equation*}
 \frac1Y K(j;a,b)=\frac{\chi_0(j/Y)}Y
 \int_{(\mathbb R/\mathbb Z)\setminus\mathfrak M}
              e(\theta j)e(-\theta(b-a))\,d\theta .
\end{equation*}
Plancherel's theorem in the integer variable bounds the norm by
\begin{equation*}
 \sup_{\theta\notin\mathfrak M}\frac1Y
 \big\|(\chi_0(\det(u,u')/Y)e(\theta\det(u,u')))_{u,u'}\big\|_{\rm op}.
\end{equation*}
By Fourier inversion in $\chi_0$ it suffices to consider
$\theta'=\theta+\nu/Y$ with $|\nu|\leqslant\lambda^B/2$. The remaining
integral is negligible by rapid decay and the trivial matrix norm
bound $O(Y)$. Dirichlet approximation with $Q=\lceil Y/\lambda^B\rceil$
gives $(c,q)=1$, $q\leqslant Q$ and $|\theta'-c/q|\leqslant1/(qQ)$.
If $q\leqslant\lambda^B$, then $\|\theta-c/q\|\leqslant2\lambda^B/Y$,
contrary to $\theta\notin\mathfrak M$.

Interchanging the two column coordinates writes
$(e(\theta'\det(u,u')))_{u,u'}$ as $T_{\theta'}\otimes T_{\theta'}^*$,
where $T_{\theta'}=(e(\theta'uv))_{|u|\leqslant A_1,\,|v|\leqslant A_2}$.
Taking absolute row sums in $T_{\theta'}T_{\theta'}^*$ gives
\begin{align*}
 \|T_{\theta'}\|^2
 &\ll\sum_{|l|\leqslant2A_1}\min(2A_2+1,\|\theta'l\|_{\mathbb R/\mathbb Z}^{-1})\\
 &\ll (A_1/q+1)(A_2+q\log(2q)),
\end{align*}
since the points $\theta'l$ are $1/(2q)$-separated modulo one on
each interval of length $q/2$. Hence by \eqref{eq:rectangle},
\begin{equation*}
 \frac{\|T_{\theta'}\|^2}Y
 \ll\frac1q+\frac1{A_1}+\frac{\log(2q)}{A_2}
          +\frac{q\log(2q)}Y
 \ll\lambda^{1-B}.
\end{equation*}
This gives the required bound for \eqref{eq:fixedD}.

\subsection{The remaining terms}

Fix $I,H$ with $I\cup H\ne\varnothing$. We apply Schur's test
to \eqref{eq:blocks} before the final projection. For the column
sum the ratio of the weights in \eqref{eq:anova} is
\begin{equation*}
 \frac{w(G\cup S)}{w(G'\cup S')}
 =\frac{\prod_{i\notin H}(a_i+1)}
        {\prod_{i\notin I}(b_i'+1)}.
\end{equation*}
Multiplying \eqref{eq:blocks} by this ratio replaces
$\prod_{i\notin H}(a_i+1)^{-1}$ by $\prod_{i\notin I}(b_i'+1)^{-1}$.
Thus if the ordinary absolute row sum is $\leqslant M_{I,H}$, the weighted
column sum is $\leqslant M_{H,I}$ by interchanging the endpoints. The norm
is at most $(M_{I,H}M_{H,I})^{1/2}$. We apply this separately to
the equality and the integral in $K$.

Fix a row $(z,G,S,\ell_S)$. The factor $(J+1)^{-t}$ averages over
the choice of $b_i'$ in each row of $G$, and hence over $D$.
For $i\notin H$ the weight of $a_i$ is
$1/(V_i(a_i+1))\leqslant1/(V_i a_i)$. For $i\in H$ we choose $a_i$
from $S\cap\mathcal P_i$ with weight $1/V_i\ll1$ and require
$[z']_{a_i}=\ell_{a_i}$. These choices determine $S'$ and its
labels by \eqref{eq:blocks}. If $H=\varnothing$, \eqref{eq:strip}
gives row sums $\ll_t1$ for the equality and $\ll_t\lambda^{3B}$
for the integral.

Let now $H\ne\varnothing$ and put
\begin{equation*}
 i_*=\max H,\qquad p=a_{i_*},\qquad
 T=\prod_{i\notin H}a_i,\qquad W=\prod_{i\in H\setminus\{i_*\}}a_i.
\end{equation*}
For the equality we have
\begin{equation*}
 j=\det(z,z')=D(b-a)=\Pi G-DpWT\equiv\Pi G\not\equiv0\pmod p,
\end{equation*}
since $p\in S$ and $S\cap G=\varnothing$. In the basis $(z,w_z)$
the vector $z'$ has coordinates $(h,j)$. The prescribed line
$\ell_p$ cannot be $[z]_p$, and any other line fixes $h/j\bmod p$.
Thus $h\equiv h_0\bmod p$ with $h_0$ independent of $D,W,T$.
Substitution in \eqref{eq:strip} gives
\begin{equation*}
 \left\|DWT\rho_z-\frac{\Pi G\,\rho_z+h_0}{p}\right\|_{\mathbb R/\mathbb Z}
 \leqslant\frac{16}p .
\end{equation*}
For fixed $p,T$ there is at most one $DW$ satisfying this inequality,
except for the $T$ excluded by \eqref{eq:distinct} with row set $H$.
Indeed, two distinct values would give a distance
$\leqslant32/p<100e^{-b_{i_*}}$. The prime factors of $D$ lie in $G$
and those of $W$ in $S$, so $DW$ determines $D,W$ separately. It
therefore determines the deletion in every row as well as all the
primes in $W$.

There are at most $tR$ choices of $p$ since $|S|\leqslant tR$. Each
permitted deletion has weight $(J+1)^{-t}$. For the exceptional
$T$ we sum over all deletions and at most $(tR)^t$ choices from $S$.
Using \eqref{eq:strip} again, the row sum for the equality is
\begin{equation*}
 \ll_t tR(J+1)^{-t}+(tR)^t F_*^{-1/5}.
\end{equation*}

For the integral fix all the primes. The neighbours $z'=B_Du'$
lie in \eqref{eq:rectangle}. As $p\nmid\det B_D=D$, the condition
$[z']_p=\ell_p$ imposes a nontrivial linear congruence on $u'$.
Solving for a coordinate with nonzero coefficient leaves
$O(Y/p+\max(A_1,A_2))$ choices. Multiplication by
$\ll\lambda^{3B}/Y$ and summation over the primes give the row bound
\begin{equation*}
 \ll_t(tR)^t\lambda^{3B}(F_*^{-1}+Y^{-1/5}).
\end{equation*}
Since $H$ or $I$ is nonempty, at least one of the two factors in
each Schur estimate admits the improved bound. Summing over $I,H$
and including the contribution of \eqref{eq:fixedD}, we obtain
\begin{equation*}
 \|P\mathsf A P\|\ll_t\lambda^{1-B}
       +\big(tR(J+1)^{-t}\big)^{1/2}
       +\lambda^{O_{t,B}(1)}F_*^{-1/10}.
\end{equation*}
The second term is $\ll_t\lambda^{1/20-t/50}$. Since
$t/25>2E+4$ and $B=E+10$, this proves Lemma~\ref{lem:operator}.
\qed

\subsection{The local lines of a primitive vector}

For a primitive vector $(u,v)^{\mathsf T}$ with $u>0$ choose $c,d$
so that $ud-vc=1$ and $0\leqslant c<u$. In the basis with columns
$(u,v)^{\mathsf T},(c,d)^{\mathsf T}$ a vector with coordinates
$z$ has first coordinate
\begin{equation*}
 uz_1+cz_2=u(z_1+(c/u)z_2).
\end{equation*}
Divisibility of this coordinate by $p$ prescribes the line
$\ker(u,c)\bmod p$ for primitive $z$. We need the joint distribution
of these lines and $c/u$.

\begin{lemma}\label{lem:root}
Let $\min(U,V)\gg x^{1/6}$ and let $S\leqslant x^{o(1)}$ be squarefree.
For each $p\mid S$ fix a line $\ell_p\subset\F_p^2$.
Let $I\subset[U,16U]$, $J\subset[V,2V]$ and $B\subset[0,1)$ be
intervals. The number of coprime pairs $(u,v)\in I\times J$ for
which $c/u\in B$ and $\ker(u,c)\bmod p=\ell_p$ for every $p\mid S$
is
\begin{equation*}
 \frac{|I|\,|J|\,|B|}{\zeta(2)}\prod_{p\mid S}\frac1{p+1}
 +O(UVx^{-1/1000}).
\end{equation*}
Here $|\cdot|$ denotes length and the error is uniform in the intervals
and the prescribed lines.
\end{lemma}

\begin{proof}
For $q\geqslant2$, $(a,q)=1$ and intervals $I_1,I_2$ of lengths
$W_1,W_2$ with $W_2\leqslant q$ we use
\begin{equation}\label{eq:root-inverses}
 \#\{(r,s)\in (I_1\times I_2)\cap\mathbb Z^2:rs\equiv a\bmod q\}
 =\frac{\varphi(q)}{q^2}W_1W_2+
 O_\epsilon\big(q^{1/2+\epsilon}(1+W_1/q)\big).
\end{equation}
Indeed, for $W_1\leqslant q$ complete the two sums modulo $q$. The
normalized Fourier coefficients are $\ll(1+|h|)^{-1}$ on least
absolute representatives. The zero frequencies give the main term
up to $O(1)$. By the Weil bound \cite[Corollary~11.12]{IK} the
other Kloosterman sums are $\ll\tau(q)q^{1/2}(h,k,q)^{1/2}$.
For $r\mid q$ we have
\begin{equation*}
 \sum_{\substack{|h|,|k|\leqslant q/2\\r\mid h,\,r\mid k\\ (h,k)\ne(0,0)}}
 \frac1{(1+|h|)(1+|k|)}\ll\frac{\log^2(2q)}r.
\end{equation*}
Using $(h,k,q)^{1/2}\leqslant\sum_{r\mid(h,k,q)}\sqrt r$ and the divisor
bound proves \eqref{eq:root-inverses}. For $W_1>q$ divide $I_1$
into intervals of length at most $q$.

In this proof write $S=ZF$, where $Z$ is the product of the primes
for which $\ell_p=\ker(0,1)$. At each $p\mid F$ the row $(u,c)$
must be proportional to a unique $(1,t)\bmod p$. Combining these
values of $t$ by the Chinese remainder theorem, the conditions are
\begin{equation*}
 Z\mid u,\qquad c\equiv tu\pmod F .
\end{equation*}
Indeed, $(u,c)=1$ by $ud-vc=1$. In particular $(u,F)=1$.

Suppose first that $V\leqslant U$. Fix $v\in J$ with $(v,Z)=1$, as is
necessary. Write $u=Zr$ and $s=d-vt$. The identity
$u(d-vt)-1=v(c-ut)$ gives the single congruence
\begin{equation*}
 rs\equiv\overline Z\pmod{vF},
\end{equation*}
also when $(v,F)>1$. We have $d/v=c/u+1/(uv)\in(0,1)$ since
$v>1$. Conversely, a solution to the congruence with $0\leqslant d/v<1$
has $1\leqslant d<v$, and $c=(ud-1)/v$ is an integer in $[0,u)$ satisfying
the required congruence.

Enlarge and shorten $B$ by $1/(UV)$ at each endpoint, intersecting
with $[0,1)$. The resulting two conditions on $d/v$ give upper and
lower bounds for the count with $c/u\in B$. Apply
\eqref{eq:root-inverses} with $r\in I/Z$ and $s$ in the corresponding
interval for $d$ translated by $-vt$. The count for this $v$ is
\begin{equation*}
 \frac{|I|\,|B|}{S}\frac{\varphi(vF)}{vF}
 +O_\epsilon\big((VS)^{1/2+\epsilon}(1+U/V)\big),
\end{equation*}
since moving the endpoints costs $O(1/V)$ in the main term.

For any interval $J'\subset[1,16T]$ we have
\begin{equation}\label{eq:root-totient}
 \sum_{\substack{v\in J'\\ (v,Z)=1}}\frac{\varphi(vF)}{vF}
 =\frac{|J'|}{\zeta(2)}\prod_{p\mid S}\frac p{p+1}
 +O(\tau(Z)\log(2T)).
\end{equation}
To see this, extract $\varphi(F)/F$ and expand the remaining factor
as $\sum_{e\mid v,(e,S)=1}\mu(e)/e$ for $(v,Z)=1$. Inclusion-exclusion
for $(v,Z)=1$ gives the main factor
$\frac{\varphi(F)}F\frac{\varphi(Z)}Z\prod_{p\nmid S}(1-p^{-2})$
and the stated error. Applying \eqref{eq:root-totient} with $J'=J$
gives the main term in the lemma for $V\leqslant U$.

For $U<V$ fix $u\in I$ with $Z\mid u$ and $(u,F)=1$. Writing
$c=tu+Fs$ gives $vs\equiv-\overline F\bmod u$ and $s\in(uB-tu)/F$.
By \eqref{eq:root-inverses} the count is
\begin{equation*}
 \frac{|J|\,|B|}F\frac{\varphi(u)}u
 +O_\epsilon\big(U^{1/2+\epsilon}(1+V/U)\big).
\end{equation*}
Write $u=Zr$ and apply \eqref{eq:root-totient} to $I/Z$ with $F,Z$
interchanged. In both cases the factor from $S$ is
$S^{-1}\prod_{p\mid S}p/(p+1)=\prod_{p\mid S}(p+1)^{-1}$.
With $W=\min(U,V)$, the total error divided by $UV$ is
\begin{equation*}
 \ll_\epsilon S^{1/2+\epsilon}W^{-1/2+\epsilon}
          +\tau(S)\log(2W)/W .
\end{equation*}
Taking $\epsilon=1/20$ proves the lemma.
\end{proof}

\subsection{The trace}

Put $U=D_0YM$, $V=K$, $\mathcal W=[U,16U]\times[V,2V]$ and
$\mathcal W_0=UV$. Consider the pairs $(P,G)$ with
$P=(u,v)^{\mathsf T}\in\mathcal W$ primitive and $\Pi G\mid u$.
Denote by $\mathcal K$ the matrix \eqref{eq:state} on these pairs.
Let $\mathcal B$ be obtained by restricting both rows and columns
to the regular pairs for the first coordinate, so that $\rho_P=c/u$
in the notation of Lemma~\ref{lem:root}. We extend $\mathcal B$
by zero to the remaining pairs.

\begin{proposition}\label{prop:trace}
For counting measure we have
\begin{align}
 \mathcal N\,\mathrm{tr}\big((\mathcal B\mathcal B^*)^R\big)
 &\ll\mathcal W_0\lambda^{-2RE},\label{eq:trace}\\
 \mathcal N\sum_{i,j}|(\mathcal K-\mathcal B)_{ij}|
 &\ll_t\mathcal W_0\big(\lambda^{3B}F_*^{-1/4}+X^{-1/10000}\big).
 \label{eq:discard}
\end{align}
\end{proposition}

\begin{proof}
Expand the trace into closed walks of length $2R$. For
\eqref{eq:discard} a single edge suffices. Let $P=(u,v)^{\mathsf T}$
be the initial vector. With $c,d$ as in Lemma~\ref{lem:root} put
\begin{equation*}
 g=\begin{pmatrix}u&c\\v&d\end{pmatrix},\qquad
 \rho=c/u,\qquad \tau(z)=z_1+\rho z_2.
\end{equation*}
Write the vectors along the walk as $gz$. Since $ud-vc=1$,
\begin{equation*}
 ge_1=P,\qquad gz=\big(u\tau(z),\,v\tau(z)+z_2/u\big)^{\mathsf T}.
\end{equation*}
In particular $\tau(z)$ is the first coordinate of $gz$ divided
by $u$. The change of basis preserves determinants and primitivity.
As $gw_z$ completes $gz$ to a unimodular basis, the parameter in
the regularity conditions at $gz$ is $\tau(w_z)/\tau(z)$ modulo one.

Let $S$ be the product of the distinct primes occurring in the lists
of the walk. For $p$ in the list at $gz$ we require
$[z]_p=\ker(u,c)\bmod p$. If two occurrences of a prime prescribe
different lines, the contribution vanishes for both the integer
vectors and the independent lines. Otherwise Lemma~\ref{lem:root}
gives one factor $(p+1)^{-1}$ for each $p\mid S$, irrespective of
the number of occurrences of $p$.

We justify the application of the lemma to the remaining conditions.
For each vertex we have $1/16\leqslant\tau(z)\leqslant16$, and for consecutive
vertices
\begin{equation*}
 \left|\frac{z'_2}{\tau(z')}-\frac{z_2}{\tau(z)}\right|
 =\frac{|\det(z,z')|}{\tau(z)\tau(z')}\ll D_0Y.
\end{equation*}
Starting from $e_1$ we obtain $|z_1|+|z_2|\ll RD_0Y$.
The same bound holds if $u,v,\rho$ vary independently over
$\mathcal W\times[0,1)$ and $gz$ is given by the displayed formula
above. We may thus use a fixed finite box of integer vectors in
both sums.

We have $\log D_0\ll_t J\lambda^\alpha$ and at most
$\exp(O_t((J+1)\lambda^\alpha))$ lists at each vertex.
Since $\log\mathcal N\ll_t(J+1)\log(J+1)$ and each entry of
\eqref{eq:state} is $\ll_t1+\lambda^{3B}$, the number of walks
in the new coordinates multiplied by $\mathcal N$ and the maximum
absolute product of their entries is at most
\begin{equation*}
 \exp\big(O_{t,B}(R(J+1)(\lambda^\alpha+\log\lambda))\big)=X^{o(1)}.
\end{equation*}
Indeed $1/10+1/25+\alpha\leqslant4/25$. Also
$\log S\ll_t R(J+1)\lambda^\alpha=o(\log X)$, and
$\min(U,V)\geqslant X^{1/6}$.

Fix the vectors $z$ and the lists along the walk. The product of
the entries of $K_0$ is independent of $u,v,\rho$. Besides the
prescribed lines we have only the conditions $gz\in\mathcal W$
and the regularity tests. Divide the region for $r=u/U,s=v/V,\rho$
into rectangular cells of side at most $X^{-1/8000}$, using
$O(X^{3/8000})$ cells. On the strip we have
\begin{equation*}
 \frac{d}{d\rho}\frac{\tau(w_z)}{\tau(z)}
 =\frac{\det(z,w_z)}{\tau(z)^2}=\frac1{\tau(z)^2}.
\end{equation*}
Each lift of an endpoint in the regularity tests therefore gives at
most one boundary point in $\rho$. There are $X^{o(1)}$ such lifts,
since we may take $|w_z|\ll1+|z|$ by the Euclidean algorithm.
The strip itself is given by affine inequalities in $\rho$, and
the boundaries of $gz\in\mathcal W$ are
\begin{equation*}
 r=\frac{c_1}{\tau(z)}\quad(c_1\in\{1,16\}),\qquad
 s=\frac{c_2-z_2/(UVr)}{\tau(z)}\quad(c_2\in\{1,2\}).
\end{equation*}
These functions have Lipschitz constants $X^{o(1)}$ as $r\geqslant1$,
$\tau(z)\geqslant1/16$ and $|z_1|+|z_2|\ll RD_0Y$. The cells meeting
the boundaries thus have total volume $\ll X^{-1/8000+o(1)}$.

Apply Lemma~\ref{lem:root} with $x=X$ on each cell, bounding the
boundary cells by their full counts. After summing over the walks
the total error is
\begin{equation*}
 \ll\mathcal W_0 X^{o(1)}
       \big(X^{-1/8000}+X^{3/8000-1/1000}\big)
 \ll\mathcal W_0 X^{-1/10000}.
\end{equation*}
The main term for a fixed walk is the integral with measure
$du\,dv\,d\rho/\zeta(2)$ times the probability of its prescribed
lines under independent uniform choice.

For each triple $u,v,\rho$ take the primitive integer vectors $z$
in the fixed box for which $gz\in\mathcal W$. They include $e_1$,
and $\tau(z')/\tau(z)\in[1/16,16]$ since the first coordinates
belong to $[U,16U]$. Let $A_\ell$ be the matrix on this set from
Lemma~\ref{lem:operator}. Each closed walk begins and ends at
$(e_1,G)$ in the new coordinates. Summing their products before
taking absolute values gives
\begin{align*}
 \mathcal N\,\mathrm{tr}\big((\mathcal B\mathcal B^*)^R\big)
 &=\frac1{\zeta(2)}\int_{\mathcal W\times[0,1)}
 \mathcal N\sum_G\E_\ell
 \big[(A_\ell A_\ell^*)^R\big]_{(e_1,G),(e_1,G)}\,du\,dv\,d\rho\\
 &\quad+O(\mathcal W_0 X^{-1/10000}).
\end{align*}
Now \eqref{eq:stripmoment} and $R\log\lambda=o(\log X)$ give
\eqref{eq:trace}.

For \eqref{eq:discard} it suffices by symmetry to sum over edges
whose initial pair fails the regularity conditions. The probability
of the lines at this pair is $w(G)$. Given these lines, the primes
of $G'\setminus G$ contribute $\prod_i(a_i+1)^{-1}$ by independence,
unless the conditions are inconsistent, in which case the probability
is zero. For each deletion and each choice of the $a_i$, there are
$O(1)$ possible neighbours for the equality and $O(Y)$ for the integral
by \eqref{eq:strip}. Averaging over the deletions and summing the
$a_i$ with their weights gives $\ll_t1+\lambda^{3B}$. As
$w_{e_1}$ may be taken to be $e_2$, we have $\rho_{e_1}=\rho$.
For each $G$ the exceptional $\rho$ have measure $\ll_t F_*^{-1/4}$.
Using $\mathcal N\sum_G w(G)\leqslant1$ and the preceding error estimate
proves \eqref{eq:discard}.
\end{proof}

\subsection{Completion of the Type II estimate}

For $i=(P,G)$ with $P=(u,v)^{\mathsf T}$ put
$g_i=\alpha_{u/\Pi G}\overline{\beta_v}$. Since there are at most
$16U/(\Pi G)$ multiples of $\Pi G$ in $[U,16U]$, we have
\begin{equation*}
 \|g\|_\infty\leqslant\lambda^2,\qquad
 \mathcal N\|g\|_2^2\ll\mathcal W_0\lambda^4
                 \mathcal N\sum_G\frac1{\Pi G}\leqslant\mathcal W_0\lambda^4.
\end{equation*}
The last inequality follows by expanding $\prod_i V_i^{J+1}$.

Put $P_0=\mathcal B\mathcal B^*$ and let $H_0$ be the maximum
number of nonzero entries in a row of $P_0^R$. For such an entry
there is a walk of length $2R$ joining its endpoints. Each step
changes $v/u$ by $O(D_0Y/U^2)$, so the determinant of the initial
and terminal vectors is $O(RD_0Y)$. For a fixed determinant the
terminal vectors differ by integer multiples of the initial primitive
vector, giving $O(1)$ possibilities in the horizontal interval.
Each terminal first coordinate has $O(\lambda)$ distinct prime
factors. It follows that
\begin{align*}
 H_0&\ll RD_0Y(C\lambda)^{t(J+1)},\\
 \log(2+H_0)&\ll_t(J+1)(\lambda^\alpha+\log\lambda)=o(R),
\end{align*}
since $1/25+\alpha\leqslant3/50<1/10$.

By positive semidefiniteness $|(P_0^R)_{ij}|\leqslant((P_0^R)_{ii}+(P_0^R)_{jj})/2$.
The same support bound holds for columns. Thus with $u_0=\overline g$
and $\langle v,w\rangle=v^*w$ we have
\begin{equation*}
 \langle u_0,P_0^Ru_0\rangle
 \leqslant H_0\|g\|_\infty^2\,\mathrm{tr}(P_0^R).
\end{equation*}
Applying Cauchy's inequality and then H\"older's inequality to the
spectral measure of $P_0$, we obtain
\begin{align*}
 |\langle u_0,\mathcal B u_0\rangle|
 &\leqslant\|u_0\|_2\langle u_0,P_0u_0\rangle^{1/2}\\
 &\leqslant\|u_0\|_2^{2-1/R}\langle u_0,P_0^R u_0\rangle^{1/(2R)}.
\end{align*}
Hence by \eqref{eq:trace},
\begin{equation*}
 \mathcal N|\langle u_0,\mathcal B u_0\rangle|
 \ll_t(\mathcal W_0\lambda^4)^{1-1/(2R)}
       (H_0\lambda^4\mathcal W_0\lambda^{-2RE})^{1/(2R)}
 \ll_t\mathcal W_0\lambda^{4-E}.
\end{equation*}
Using \eqref{eq:discard} with $\|g\|_\infty^2\leqslant\lambda^4$ and
$\mathcal W_0=D_0YMK\asymp D_0YX$ gives
\begin{equation}\label{eq:pair}
 \mathcal N\left|\sum_{i,j}g_i\overline{g_j}\mathcal K_{ij}\right|
 \ll_t D_0YX\lambda^{4-E}.
\end{equation}

We now sum over $D_0$. The vectors at the two ends of an edge are
$(Dbm,s)^{\mathsf T}$ and $(Dar,k)^{\mathsf T}$. Their determinant
is $D(bmk-ars)$ and $g_i\overline{g_j}=\alpha_m\beta_k
\overline{\alpha_r\beta_s}$. Conversely, fix a nonzero summand in
\eqref{eq:Qminor} and a choice of the common primes avoiding $ab$.
Both vectors belong to $\mathcal W$ since $D_0\leqslant D<2D_0$,
$a,b\in[Y,4Y]$, $m,r\sim M$ and $k,s\sim K$. If $bmk=ars$, then
$a\mid mk$ by coprimality. This is impossible since $a>1$ has all
prime factors below $Z$ and $P^-(mk)>Z$. Thus
\begin{equation*}
 0<|bmk-ars|\leqslant8Y<Z.
\end{equation*}
A prime dividing both coordinates of either vector would divide
$s$ or $k$, hence exceed $Z$. It could not divide $D$ and would
therefore divide $bmk-ars$, a contradiction. Both vectors are
primitive, so this choice gives exactly one edge in exactly one
dyadic interval for $D$.

Multiply the complex sum in \eqref{eq:pair}, including $\mathcal N$,
by $\mathcal V^2/D_0$. The coefficient of the given summand for
this choice of common primes becomes
\begin{equation*}
 \frac{\mathcal N\mathcal V^2}{D(J+1)^t\mathcal V}
 =\frac1D\prod_{i=1}^t\frac{J!}{V_i^J}.
\end{equation*}
This is the probability of obtaining the specified unordered sets
in $J$ independent draws from each $\mathcal P_i$ with probabilities
$1/(pV_i)$. The draws in each row must be distinct and avoid
$a_i,b_i'$. As each point mass is $\ll F_*^{-1}$, the probability
of any coincidence or forbidden choice is $\ll_t(J+1)^2/F_*$
uniformly in $a,b$.

There are $O_t(\lambda)$ intervals for $D$. Summing \eqref{eq:pair}
with the preceding multipliers and using the absolute bound following
\eqref{eq:Qminor} for the excluded draws gives
\begin{equation*}
 \ll_t XY\left(\lambda^{5-E}+
        \lambda^{3B+8}\frac{(J+1)^2}{F_*}\right)
 \ll_t XY\lambda^{-2A-6}
\end{equation*}
for the left side of \eqref{eq:Qminor}. The initial Cauchy inequality
now gives $\ll_t X\lambda^{-A-3}$ for each $Y$. Summing over the
$O_t(\lambda)$ possible $Y$ proves Theorem~\ref{thm:typeii}.
\qed

\begin{corollary}\label{cor:bilinear}
Let $\mathcal A$ consist of products of one prime from each of $t$
fixed bands of Section~\ref{ma:section}. For fixed $A>0$,
$t\geqslant t_0(A+6)$, $B\geqslant4A+100$ and $N\leqslant X\leqslant N^2$, we have
\begin{equation}\label{eq:bilinear}
 \sum_{\substack{a\in\mathcal A,\,H\geqslant1\\X<aH+1\leqslant2X}}
 \xi(a)\gamma(H)(\Lambda_0-C_{\lambda^B})(aH+1)
 \ll X\lambda^{-A}
\end{equation}
uniformly for $|\xi|,|\gamma|\leqslant1$. The implied constant may depend
on the fixed bands, $\alpha,A$ and $B$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:typeii} with $A+6$ in place of $A$ gives
\eqref{ti:typeii}. The result follows from Proposition~\ref{ti:reduction}.
\end{proof}

\section{Primes in arithmetic progressions}\label{sec:scales}

For fixed $D$ and $m\sim M$ the prime $1+\Delta^2Dmn$ lies in
the residue class $1\bmod \Delta^2Dm$. In
Section~\ref{sec:finish} we shall also impose congruence conditions
on $n$. Since $D$ may exceed every fixed power of $\log N$, we
need a corresponding saving in the mean error over the moduli.

Put $Z_0=\exp(\lambda^{1/4})$. For some sufficiently small absolute
constant $c_0>0$ we can choose an unbounded sequence of integers $N$
such that no primitive Dirichlet $L$-function of conductor at most
$Z_0$ has a zero in
\begin{equation}\label{eq:scales}
 \Re s>1-c_0/\log Z_0,\qquad |\Im s|\leqslant Z_0 .
\end{equation}
Indeed, take $N_j=\lfloor\exp(2^{4j})\rfloor$ and write
$Z_j=Z_0(N_j)$. For all large $j$ we have $Z_{j+1}\leqslant Z_j^3$.
By the Landau--Page theorem and the classical zero-free region
\cite[Chapter~5]{IK}, at level $Z_{j+1}$ there is at most one zero
in \eqref{eq:scales} with $c_0$ replaced by $3c_0$. This region
contains both regions at levels $Z_j,Z_{j+1}$ with constant $c_0$.
If \eqref{eq:scales} fails at both levels, the same real zero is
responsible for both failures. Failure at every sufficiently large
$j$ would therefore give a fixed zero $\beta<1$ with
$1-\beta<c_0/\log Z_j$ for arbitrarily large $j$, a contradiction.
We include the character of conductor one throughout.

\begin{lemma}\label{lem:BV}
Let $N$ belong to the sequence just chosen. Fix $0<\nu\leqslant1/4$ and
$c_1>0$. For $N^{1/2}\leqslant Y\leqslant N^3$ put
\begin{equation*}
 Q=Y^{1/2}\exp(-c_1\lambda^\nu),\qquad
 E(Y;q)=\max_{(a,q)=1}\sup_{1\leqslant t\leqslant Y}
 \left|\sum_{\substack{n\leqslant t\\n\equiv a\bmod q}}\Lambda_0(n)
                   -\frac{t}{\varphi(q)}\right|.
\end{equation*}
Then for some $c=c(\nu,c_1)>0$ we have
\begin{equation*}
 \sum_{q\leqslant Q} E(Y;q)\ll_{\nu,c_1} Y\exp(-c\lambda^\nu).
\end{equation*}
\end{lemma}

\begin{proof}
We first replace $\Lambda_0$ by $\Lambda$ in the definition of
$E(Y;q)$, writing $E_\Lambda(Y;q)$ for the resulting error.
For $\chi$ primitive of conductor $r$ put
\begin{equation*}
 B(\chi)=\sup_{1\leqslant t\leqslant Y}
 \left|\sum_{n\leqslant t}\Lambda(n)\chi(n)-1_{r=1}t\right|.
\end{equation*}
Passing from a character modulo $q$ to its inducing character costs
at most $\sum_{p\mid q}\sum_{p^j\leqslant Y}\log p\ll(\log Y)^2$.
By orthogonality we obtain
\begin{align}
 \sum_{q\leqslant Q}E_\Lambda(Y;q)
 &\ll Q(\log Y)^2+\sum_{r\leqslant Q}
   \sumstar_{\chi\bmod r}B(\chi)
   \sum_{\substack{q\leqslant Q\\r\mid q}}\frac1{\varphi(q)}\notag\\
 &\ll Q(\log Y)^2+(\log Y)\sum_{r\leqslant Q}\frac1{\varphi(r)}
                 \sumstar_{\chi\bmod r} B(\chi), \label{eq:mean-primitive}
\end{align}
since $\varphi(rl)\geqslant\varphi(r)\varphi(l)$.

Suppose first that $r\leqslant Z_0^{1/4}$. For $t\leqslant Y^{1/2}$ the
trivial estimate suffices. Otherwise we move $t$ to a half-integer,
at a cost $O(\log Y)$, and apply the truncated explicit
formula~\cite[Chapter~5]{IK} at a height $T\in[Z_0/2,Z_0]$. This gives
\begin{equation*}
 \sum_{n\leqslant t}\Lambda(n)\chi(n)-1_{r=1}t
 =-\sum_{|\Im\rho|\leqslant T}\frac{t^\rho}{\rho}
      +O\big((1+Y/Z_0)(\log Y)^2\big).
\end{equation*}
Here $\rho$ runs over the nontrivial zeros of $L(s,\chi)$.
By \eqref{eq:scales} and the functional equation,
$c_0/\log Z_0\leqslant\Re\rho\leqslant1-c_0/\log Z_0$.
Counting zeros in intervals of unit length gives
$\sum_{|\Im\rho|\leqslant T}|\rho|^{-1}\ll(\log Z_0)^2$. Consequently
\begin{equation*}
 B(\chi)\ll Y\exp\left(-\frac{c_0\log Y}{2\log Z_0}\right)
 (\log Z_0)^2+\frac Y{Z_0}(\log Y)^2
 \ll YZ_0^{-1}(\log Y)^3.
\end{equation*}
These conductors contribute $\ll YZ_0^{-3/4}(\log Y)^4$ to
\eqref{eq:mean-primitive}.

For $Z_0^{1/4}\leqslant U\leqslant Q$, dividing the mean value estimate of
Akbary and Hambrook~\cite[Theorem~1.2]{AH} at $2U$ by $U$, we have
\begin{align*}
 \sum_{U<r\leqslant 2U}\frac1{\varphi(r)}
      \sumstar_{\chi\bmod r} B(\chi)
 &\ll (\log Y)^{7/2}
 \left(\frac YU+Y^{1/2}U+Y^{2/3}U^{1/2}+Y^{5/6}\right)\\
 &\ll (\log Y)^{7/2}
 \left(YZ_0^{-1/4}+Ye^{-c_1\lambda^\nu}+Y^{11/12}\right).
\end{align*}
Summing over $O(\lambda)$ dyadic intervals in \eqref{eq:mean-primitive}
and removing the higher prime powers at a cost
$O(QY^{1/2}(\log Y)^2)$ proves the lemma.
\end{proof}

\section{The mixed prime weights}\label{sec:additive}

Let $k\geqslant1$, $s=2k+1$ and let $N$ run through the sequence in
\eqref{eq:scales}. Put $\Delta=(k+3)!$ and $w=\lambda^{1000(k+1)}$.
For $d\mid D$ we write
\begin{equation*}
 f=D/d,\qquad x=\Delta fm,\qquad y=\Delta dn,\qquad
 m\sim M,\quad n\sim N.
\end{equation*}
Then $xy=\Delta^2Dmn$ is independent of $d$. We shall use this
identity to remove $\Lambda_0(xy+1)$ before estimating the weights at
\begin{equation*}
 T_{j,d}=1+jx+b_j^*y,\qquad
 b_1^*=1,\quad b_j^*=h\quad (2\leqslant j\leqslant k).
\end{equation*}

We take $M,H,X$ and $\alpha$ as follows.
\begin{enumerate}
\item[(I)] For Theorem~\ref{thm:main}, let $0<c_s<1/10$ be as in
\eqref{eq:leng}, put $\kappa_k=\min\{1/10,c_s/2\}$ and take
$0<\kappa<\kappa_k$. Put
\begin{equation*}
 H=\exp(\lambda^\kappa),\qquad M=\lfloor N/H\rfloor,\qquad
 X=\lceil N\exp(3\lambda^\kappa)\rceil,\qquad \alpha=\kappa/5.
\end{equation*}
\item[(II)] For Theorem~\ref{thm:power}, assume \eqref{eq:pg}
and \eqref{eq:mix-range} and put
\begin{equation*}
 H=N^\delta,\qquad M=\lfloor N^{1-\varepsilon}\rfloor,\qquad
 X=\lceil N^{1+\delta}\exp(3\lambda^{1/10})\rceil,\qquad \alpha=1/50.
\end{equation*}
\end{enumerate}
Let $h$ be admissible for $H$. Suppose that $D$ is squarefree,
that every prime factor of $D$ exceeds $k+3$, and that
$\log D\leqslant\lambda^{3\alpha}$. In either case
$DM=o(N)$, and $M=N^{1-o(1)}$ in (I), $M\gg N^{0.99}$ in (II).

For a nonempty set $\mathcal D$ of divisors of $D$ and complex
weights $|b_d(n)|\leqslant3\lambda$, write
\begin{equation*}
 \mathcal T(F)=\E_{d\in\mathcal D}
 \sum_{m\sim M,\,n\sim N}
 \Lambda_0(x+1)\Lambda_0(xy+1)b_d(n)
 \prod_{j=1}^k F(T_{j,d}).
\end{equation*}

\begin{lemma}\label{lem:mixed}
If $|\mathcal D|\geqslant\lambda^{100(k+1)}$, then
\begin{equation}\label{eq:mixed-switch}
 \mathcal T(\Lambda_0)=\mathcal T(C_w)+O(MN\lambda^{-5})
\end{equation}
uniformly in $D,h$ and the weights $b_d$.
\end{lemma}

\subsection{Averaging over divisors}

Writing
\begin{equation*}
 B_d(F_1,F_2)=\prod_{j=1}^k F_1(T_{j,d})-\prod_{j=1}^k F_2(T_{j,d}),
\end{equation*}
we have
\begin{align*}
 \frac{\mathcal T(\Lambda_0)-\mathcal T(C_w)}{MN}
 &=\E_{m\sim M,n\sim N}\Lambda_0(1+\Delta^2Dmn)\\
 &\qquad{}\times\E_{d\in\mathcal D}
 \Lambda_0(1+\Delta Dm/d)b_d(n)B_d(\Lambda_0,C_w).
\end{align*}
Applying Cauchy's inequality in $m,n$ and expanding the square of
the inner average, we obtain
\begin{align}
 \frac{|\mathcal T(\Lambda_0)-\mathcal T(C_w)|^2}{(MN)^2}
 &\ll_k\lambda^2\E_{d,d'\in\mathcal D}
 \E_{m\sim M,n\sim N} A_{d,d'}(m)B_{d,d'}(n)
 \notag\\
 &\hspace{37mm}{}\times B_d(\Lambda_0,C_w)
             \overline{B_{d'}(\Lambda_0,C_w)}. \label{eq:mix-cs}
\end{align}
Here we have written
\begin{equation*}
 A_{d,d'}(m)=\Lambda_0(1+\Delta Dm/d)\Lambda_0(1+\Delta Dm/d'),
 \qquad B_{d,d'}(n)=b_d(n)\overline{b_{d'}(n)}.
\end{equation*}
Both weights are $O_k(\lambda^2)$. Since $C_w\ll\log(2w)$, the
terms with $d=d'$ contribute $O_k(\lambda^{2k+6}/|\mathcal D|)$
to the right hand side of \eqref{eq:mix-cs}.

Fix $d\ne d'$. On expanding the two differences we have the $2k+2$
arguments
\begin{equation*}
 m,\quad n,\quad 1+\Delta(jDm/e+b_j^*en)
 \qquad (1\leqslant j\leqslant k,\ e\in\{d,d'\}).
\end{equation*}
Their linear parts are pairwise nonproportional. Indeed, proportionality
of two mixed forms would give
$j b_{j'}^*(e')^2=j'b_j^*e^2$. As $(D,jj'b_j^*b_{j'}^*)=1$,
we have $e=e'$, and hence $j=j'$ by the choice of $h$.
The same holds over $G=\F_p$ as in Section~\ref{sec:intro},
since the determinants are $O_k(D^2h)<p$. Moreover
$X^{9/10}\leqslant T_{j,e}\leqslant X$ for all sufficiently large $N$.
We may therefore regard the mixed weights as functions on $G$
extended by zero from $[1,X]$.

To estimate the error in replacing one of the $2k$ prime weights,
we have $s=2k+1$ other forms. For each of these, except $m$, we
shall take differences along its kernel. The lengths of the two
intervals restrict the translations we can use. In (II) the loss
from extending both intervals to $G$ at the outset would affect
the range of $\varepsilon$ and $\delta$ in \eqref{eq:mix-range}.

\subsection{A bound for a rectangle}

\begin{lemma}\label{lem:rect}
Let $s\geqslant3$, $G=\F_p$ with $p$ prime, and let $I,J$ be
intervals of consecutive residues of lengths $1\leqslant M\leqslant N\leqslant p$.
Let $L,L_1,\ldots,L_{s-1}$ be affine forms in $m,n$ whose linear
parts, together with $m$, are nonzero and pairwise nonproportional.
Suppose $L_{s-1}=n$. For $|u|,|f_i|\leqslant1$ and any complex function
$F$ on $G$, put
\begin{equation*}
 A=\left|\E_{m\in I,n\in J}
 u(m)F(L(m,n))\prod_{i=1}^{s-1}f_i(L_i(m,n))\right|.
\end{equation*}
Then
\begin{equation}\label{eq:rectangle-gvn}
 A^{2^s}\ll_s
 \left(\frac pN\right)^s
 \min\left\{\left(\frac pM\right)^{s-1},p\right\}
 \|F\|_{U^s(G)}^{2^s}.
\end{equation}
More precisely, let $v_i=(1,c_i)$ span the kernel of the linear
part of $L_i$ and let $|t|_p$ be the least absolute value of an
integer representative of $t\in G$. For any nonempty sets
$T_i\subseteq\{t\in G:|t|_p\leqslant M,\ |c_i t|_p\leqslant N\}$ we have
\begin{equation}\label{eq:rectangle-directions}
 A^{2^s}\ll_s \left(\frac pN\right)^2
 \left(\prod_{i=1}^{s-1}\frac p{|T_i|}\right)\|F\|_{U^s(G)}^{2^s}.
\end{equation}
\end{lemma}

\begin{proof}
Multiplying $u,f_{s-1}$ by $1_I,1_J$ respectively, we may sum over
$G^2$ with weight $1/(MN)$. As the coefficient of $n$ in $L_i$ is
nonzero, $v_i$ is well defined. Put $d_i=L(v_i)-L(0,0)\ne0$.

Write $\Delta_b F(z)=F(z)\overline{F(z+b)}$. For $1\leqslant i\leqslant s-1$
let $h_i=t_i'-t_i$, where $t_i,t_i'$ are chosen independently and
uniformly from $T_i$, independently for different $i$. We claim that
\begin{align*}
 A^{2^i}
 &\ll_s\E_{h_1,\ldots,h_i}\frac1{MN}\sum_{z=(m,n)\in G^2}
 \Delta_{h_1v_1}\cdots\Delta_{h_iv_i}
 \left(u(m)F(L(z))\prod_{j=i+1}^{s-1} f_j(L_j(z))\right).
\end{align*}
Indeed, after $i-1$ steps translate $z$ by $t_iv_i$ and average over
$t_i\in T_i$. All the factors arising from $L_i$ are independent of
$t_i$. Before translation the product still contains $u(m)$ and
$f_{s-1}(n)$, since we remove the latter last. Thus all translates
are supported in a common rectangle of side lengths at most $3M,3N$.
By Cauchy's inequality in $z,h_1,\ldots,h_{i-1}$, the factors
arising from $L_i$, restricted to this rectangle, cost at most $9$
after squaring. We may now sum the squared modulus of the remaining
average over all $z\in G^2$. Expanding in $t_i,t_i'$ and changing
the base point to $z+t_iv_i$ proves the claim.

Taking $i=s-1$, the product of the differences of $u$ is bounded
in modulus by $1_I(m)$. Since $n\mapsto L(m,n)$ is a bijection,
\begin{equation*}
 A^{2^{s-1}}\ll_s\frac pN\,\E_{\mathbf h}
 \left|\E_{x\in G}
 \Delta_{d_1h_1}\cdots\Delta_{d_{s-1}h_{s-1}}F(x)\right|.
\end{equation*}
By Cauchy's inequality in $\mathbf h$ and the bound
$\Pr(d_i h_i=a)\leqslant |T_i|^{-1}$, we obtain
\begin{align*}
 A^{2^s}
 &\ll_s \left(\frac pN\right)^2\prod_{i=1}^{s-1}\frac p{|T_i|}
 \E_{\mathbf b\in G^{s-1}}
 \left|\E_{x\in G}\Delta_{b_1}\cdots\Delta_{b_{s-1}}F(x)\right|^2.
\end{align*}
This gives \eqref{eq:rectangle-directions} by the definition of $U^s$.

For $L_{s-1}=n$ take $T_{s-1}=\{0,\ldots,M-1\}$. For $i<s-1$,
divide $G$ into $\lceil p/N\rceil$ consecutive intervals of length
at most $N$. By Cauchy's inequality there are at least
$M^2/\lceil p/N\rceil$ pairs $0\leqslant a,a'<M$ for which $c_i a,c_i a'$
belong to the same interval. Each difference $a-a'$ occurs at most
$M$ times. Taking these differences for $T_i$ gives $|T_i|\gg MN/p$,
whence the first bound in \eqref{eq:rectangle-gvn}.

For the other bound, by Cauchy's inequality there is an $m\in I$
such that $A^2\leqslant\E_{n\in J} H(n)$, where
$H(n)=|F(L(m,n))|^2$. Put $r=s-1$, $V=\{0,\ldots,N-1\}$ and
$K=J-\{0,\ldots,r(N-1)\}$ in $G$. Since $N\leqslant |K|\leqslant sN$ and
$J\subseteq K+\sum_i a_i$ for every $\mathbf a\in V^r$,
\begin{equation*}
 A^2\leqslant s\,\E_{t\in K,\,\mathbf a\in V^r}
 H(t+a_1+\cdots+a_r).
\end{equation*}
Applying Jensen's inequality in $t$ and then Cauchy's inequality
successively in the $r$ coordinates gives
\begin{align*}
 A^{2^s}
 &\ll_s \E_{t\in K,\,\mathbf a,\mathbf a'\in V^r}
       \prod_{\omega\in\{0,1\}^r} H(x+\omega\cdot\mathbf h)
 \leqslant \left(\frac pN\right)^s\|H\|_{U^r(G)}^{2^r}.
\end{align*}
Here $x=t+\sum_i a_i$, $h_i=a_i'-a_i$. In the last inequality
we used $H\geqslant0$ and the fact that, for fixed $\mathbf a$, each
$(x,\mathbf h)$ occurs with probability at most $1/(|K|N^r)$.
By affine invariance and the term $b=0$ in the following sum,
\begin{equation*}
 \|H\|_{U^r(G)}^{2^r}=\||F|^2\|_{U^r(G)}^{2^r}
 \leqslant \sum_{b\in G}\|\Delta_b F\|_{U^r(G)}^{2^r}
 =p\|F\|_{U^s(G)}^{2^s}.
\end{equation*}
This proves \eqref{eq:rectangle-gvn}.
\end{proof}

\subsection{The two prime approximations}

We return to the inner average in \eqref{eq:mix-cs} with $d\ne d'$.

Put $Q_L=\exp((\log X)^{1/10})$ and
$C_{<Q_L}(t)=\prod_{p<Q_L}\frac{p}{p-1}1_{p\nmid t}$.
In (I) we use Leng~\cite[Theorem~7]{Leng} with index $s-1$, which gives
\begin{equation}\label{eq:leng}
 \|\Lambda-\Lambda_{\rm Siegel}\|_{U^s(G)}
 \ll_s\exp(-(\log X)^{c_s}),\qquad
 \Lambda_{\rm Siegel}(t)=C_{<Q_L}(t)(1-\chi_*(t)t^{\beta_*-1})
\end{equation}
for some $c_s>0$, which we may take smaller than $1/10$.
Here we used the normalization in Section~\ref{sec:intro} for the
functions restricted to $[1,X]$. The second term in the model is
omitted unless there is an exceptional real zero $\beta_*$ of a real
primitive character $\chi_*$ of conductor at most $Q_L$.

Since $Q_L\leqslant Z_0$, \eqref{eq:scales} gives
$1-\beta_*\geqslant c_0/\log Z_0$. For $t\geqslant X^{1/2}$ the correction is
therefore $O(\lambda\exp(-c\lambda^{3/4}))$. For the remaining $t$
and for the $O(X^{1/2}\log X)$ higher prime powers we use
\begin{equation*}
 \|F1_E\|_{U^s(G)}\leqslant\|F\|_\infty(|E|/p)^{1/2^s},
\end{equation*}
which follows by restricting the initial vertex of the cube. Thus
\begin{equation}\label{eq:leng-clean}
 \|\Lambda_0-C_{<Q_L}\|_{U^s(G)}
 \ll_s\exp(-c(\log X)^{c_s}).
\end{equation}
Expanding the differences in \eqref{eq:mix-cs}, we replace $\Lambda_0$
at the mixed arguments by $C_{<Q_L}$ one at a time. All the other
weights are bounded by powers of $\lambda$. By
\eqref{eq:rectangle-gvn}, \eqref{eq:leng-clean} and
$\log(p/M)\ll_s\lambda^\kappa$, the error in the inner average is
\begin{equation*}
 \ll_k\lambda^{O_k(1)}
 \exp\big(O_k(\lambda^\kappa)-c(\log X)^{c_s}\big)
 \ll_{A,k,\kappa}\lambda^{-A}
\end{equation*}
for every fixed $A>0$.

We next truncate the products over primes. In (I) we have first
applied \eqref{eq:leng-clean} since the trivial bound for the
truncation is too large for this estimate. In (II) we truncate
$C_w$ before introducing $\FourierWeight{v}$, so that only powers
of $\lambda$ occur in estimating the truncation error.

Put $S=\lfloor\sqrt{\lambda}\rfloor$. For $\mathcal Q$ equal to
$\{p:p\leqslant w\}$ or $\{p:p<Q_L\}$, write
\begin{equation*}
 g_p(t)=\frac{p}{p-1}1_{p\nmid t}-1,\qquad
 C_{\mathcal Q}=\prod_{p\in\mathcal Q}(1+g_p),\qquad
 G_{\mathcal Q}(t)=
 \sum_{\substack{a\mid\prod_{p\in\mathcal Q}p\\\omega(a)\leqslant S}}
 \prod_{p\mid a}g_p(t).
\end{equation*}
We denote the two truncations by $G_w,G_{<Q_L}$, respectively.
Here $\omega(a)$ counts the distinct prime factors of $a$. We have
$w<Q_L$ for large $N$, and
$\prod_{p\mid a}g_p(t)=\mu(a)c_a(t)/\varphi(a)$ for squarefree $a$.
Both $a$ and $\|G_{\mathcal Q}\|_\infty$ are at most $Q_L^S=N^{o(1)}$.

For $J_0=8k$ we claim that, uniformly in $j,d$,
\begin{equation}\label{eq:mix-trunc}
 \|(C_{\mathcal Q}-G_{\mathcal Q})(T_{j,d})\|_{L^{J_0}(m,n)}
 \ll_{A,k}\lambda^{-A}
\end{equation}
for any $A>0$, with probability measure on the rectangle.
Grouping the omitted terms by their first $S+1$ primes, and using
Mertens' theorem for the product over the remaining primes, we have
\begin{equation*}
 |C_{\mathcal Q}(u)-G_{\mathcal Q}(u)|
 \ll \log(2Q_L)
 \sum_{\substack{p_1<\cdots<p_{S+1}\\ p_i\in\mathcal Q}}
 \prod_{i=1}^{S+1}|g_{p_i}(u)|.
\end{equation*}
On raising to the power $J_0$, let $P$ be the product of the distinct
primes in a summand. As $P\leqslant Q_L^{J_0(S+1)}=N^{o(1)}$, its mean
over the rectangle is at most twice its complete mean modulo $P$,
by counting the representatives of each residue class. For $p\mid P$
and $1\leqslant a\leqslant J_0$ we have
\begin{equation*}
 \E_{m,n\bmod p}|g_p(T_{j,d})|^a\leqslant 2/p.
\end{equation*}
Indeed $T_{j,d}$ is either uniform modulo $p$ or identically one.
Each prime occurs in one of $2^{J_0}-1$ nonempty subsets of the
$J_0$ factors. Inserting $2^{\omega(P)-S-1}\geqslant1$, we bound the
$J_0$th moment in \eqref{eq:mix-trunc} by
\begin{equation*}
 \ll_k (\log(2Q_L))^{J_0}2^{-S}
 \prod_{p<Q_L}\left(1+\frac{4(2^{J_0}-1)}p\right)
 \ll_k 2^{-S}(\log(2Q_L))^{O_k(1)}.
\end{equation*}
This proves \eqref{eq:mix-trunc}. In particular
$\|G_{\mathcal Q}(T_{j,d})\|_{L^{J_0}}\ll_k\lambda$. By telescoping
and H\"older's inequality we may make these replacements at a cost
$O_{A,k}(\lambda^{-A})$ in any normalized average with at most
$J_0$ such factors and other weights bounded by fixed powers of $\lambda$.

Write $B_d(F)=B_d(F,G_w)$. In (I) we have thus replaced the two
differences in \eqref{eq:mix-cs} by $B_d(G_{<Q_L})$ and its
conjugate with $d'$ in place of $d$. In (II) we have so far
obtained $B_d(\Lambda_0)\overline{B_{d'}(\Lambda_0)}$.

To apply \eqref{eq:pg} in (II) we first bound $\FourierWeight{v}$.
With $R=X^v$, Jutila's density theorem~\cite[Theorem~1]{Jut} gives
\begin{equation*}
 \sum_{q\leqslant R}\sumstar_{\chi\bmod q}
 \#\{\rho\in\mathcal Z_\chi:1-\Re\rho\leqslant u\}
 \ll (X^{4v})^{7u}\qquad(0\leqslant u\leqslant3/20).
\end{equation*}
Here we may enlarge the conductor bound to the height $X^{4v}$,
and conjugation permutes the primitive characters. Splitting the
zeros according to $j\leqslant(1-\Re\rho)\log X<j+1$, with the last
strip cut off at $u=3/20$, we obtain
\begin{equation}\label{eq:zero-weight}
 \sum_{q\leqslant R}\sumstar_{\chi\bmod q}
 \sum_{\rho\in\mathcal Z_\chi}X^{-0.44(1-\Re\rho)}
 \ll \sum_{j\geqslant0}\exp(28v(j+1)-0.44j)\ll1 .
\end{equation}
Since $|c_r(t)|\leqslant(r,t)$ and
$\sum_{r\leqslant R}(r,t)/r\ll\tau(t)\log(2R)$,
we have $|F_{\chi,R}(t)|\ll\tau(t)(\log(2X))^3$. It follows
from \eqref{eq:zero-weight} and $t\geqslant X^{9/10}$ on the support
of the model that $\|\FourierWeight{v}\|_\infty\leqslant X^{o(1)}$.

In replacing a mixed prime weight by $\FourierWeight{v}$, we
apply \eqref{eq:rectangle-directions} with this argument as $L$.
The other weights cost $X^{o(1)}$ on normalizing. For $n$ we have
$M$ translations. For each remaining $T_{j,e}$ we use
\begin{equation*}
 (m,n)\longmapsto(m+b_j^*e^2u,\,n-jDu),\qquad
 0\leqslant u<M/(b_j^*e^2),\quad u\in\mathbb Z.
\end{equation*}
These translations preserve $T_{j,e}$, and the two displacements
are less than $M$ and at most $kDM=o(N)$, respectively. Hence
$|T_i|\geqslant M/(b_j^*e^2)$ in this direction. Among the $s-2$ remaining
mixed forms at most $2k-2=s-3$ have $j\geqslant2$. Since $D=N^{o(1)}$,
\eqref{eq:pg} and \eqref{eq:rectangle-directions} bound the error
in the inner average by
\begin{align}
 &\ll \left((p/N)^2(p/M)^{s-1}h^{s-3}\right)^{1/2^s}
 X^{-\sigma+o(1)}\notag\\
 &\ll N^{\theta_s(\varepsilon+2\delta)-(1+\delta)\sigma+o(1)}
 \ll N^{-\eta/2}. \label{eq:power-essential}
\end{align}
Here $p=N^{1+\delta+o(1)}$, $h\leqslant N^\delta$ and
$2\delta+(s-1)(\varepsilon+\delta)+(s-3)\delta
=(s-1)(\varepsilon+2\delta)$. Conjugating a factor does not change
its Gowers norm. This is the only use of \eqref{eq:pg}.

\subsection{Completion in four variables}

Put $F_*=G_{<Q_L}$ in (I) and $F_*=\FourierWeight{v}$ in (II).
It remains to estimate
\begin{equation*}
 \E_{m\sim M,n\sim N} A_{d,d'}(m)B_{d,d'}(n)H(m,n),
 \qquad H(m,n)=B_d(F_*)\overline{B_{d'}(F_*)}.
\end{equation*}
To complete the average of the periodic factors in $H$, we first
remove the two weights depending on $m$ and $n$ separately.
By Cauchy's inequality in $n$, the square of the modulus is at most
\begin{equation*}
 \|B_{d,d'}\|_\infty^2\,
 \E_{m_0,m_1\sim M} A_{d,d'}(m_0)\overline{A_{d,d'}(m_1)}
 \E_{n\sim N} H(m_0,n)\overline{H(m_1,n)} .
\end{equation*}
Applying Cauchy's inequality in $m_0,m_1$ and expanding the square
of the last average gives
\begin{align}
 &\left|\E_{m\sim M,n\sim N} A_{d,d'}(m)B_{d,d'}(n)H(m,n)\right|
 \notag\\
 &\qquad\ll_k \lambda^4
 \left(\E_{m_0,m_1\sim M,\,n_0,n_1\sim N}
 \prod_{r,t\in\{0,1\}}\mathcal C^{r+t}H(m_r,n_t)\right)^{1/4}.
 \label{eq:mixbox}
\end{align}
The $J_0=8k$ arguments on the right are
\begin{equation}\label{eq:mix-forms}
 U_i=1+\alpha_{j,e}m_r+\beta_{j,e}n_t,\qquad
 \alpha_{j,e}=\Delta jD/e,\qquad \beta_{j,e}=\Delta b_j^*e,
\end{equation}
where $i=(j,e,r,t)$, $1\leqslant j\leqslant k$, $e\in\{d,d'\}$ and $r,t\in\{0,1\}$.

In (I) write $G_{<Q_L}=G_w+(G_{<Q_L}-G_w)$ in $B_e(G_{<Q_L})$.
The term with $G_w$ at every argument cancels. Hence at least one
denominator in each remaining product has a prime factor exceeding $w$.
For a fixed tuple of denominators their least common multiple is at
most $Q_L^{SJ_0}$. Since $|g_p|\leqslant1$, completing over the four
intervals modulo this least common multiple costs $O_k(Q_L^{SJ_0}/M)$.
There are $O_k(Q_L^{SJ_0})$ tuples, giving a total error
$O_k(Q_L^{2SJ_0}/M)=O_k(N^{-1/2})$.

In (II), by the definition of $\FourierWeight{v}$ in
Section~\ref{sec:intro} (see also \cite{PG}), we write
\begin{equation*}
 F_*=G_w+(M_R-G_w)+(F_*-M_R)
\end{equation*}
on $[X^{9/10},X]$. Each product left in $B_e(F_*)$ contains either
a zero term or a factor $M_R-G_w$. Fixing the zeros in the expansion
of \eqref{eq:mixbox}, each factor takes the form
\begin{equation}\label{eq:mix-each}
 U_i^{-u_i+i\tau_i}\frac{q_i}{\varphi(q_i)}
 \chi_i(U_i)\sum_{a\in\mathcal R_i}\prod_{p\mid a}g_p(U_i)
\end{equation}
up to sign and conjugation. Here a zero $1-u_i+i\tau_i$ corresponds
to a primitive character $\chi_i$ of conductor $q_i\leqslant R$,
$|\tau_i|\leqslant X^{4v}$ and $\mathcal R_i$ consists of the squarefree
$a\leqslant R/q_i$ coprime to $q_i$. For $G_w$ and $M_R-G_w$ we take
$q_i=1$, $\chi_i=1$, $u_i=\tau_i=0$. Since $w^S\leqslant R$, the latter
difference consists precisely of the squarefree $a\leqslant R$ with a prime
factor exceeding $w$ or with $\omega(a)>S$.

By the Gauss sum formula, the sum of the absolute Fourier coefficients
of $q_i\chi_i/\varphi(q_i)$ is $\sqrt{q_i}$. For
$\mu(a)c_a/\varphi(a)$ this sum is one. Thus the periodic part of
\eqref{eq:mix-each} has frequencies of denominator at most $R$ and
the sum of the absolute coefficients is at most
$\sqrt{q_i}\lfloor R/q_i\rfloor\leqslant R$.
In the product of the $J_0$ expansions, any nonconstant phase has a
frequency at distance at least $R^{-J_0}$ from the integers in some
coordinate. Summing first in this coordinate by partial summation,
the total contribution of all such phases is
\begin{equation*}
 \ll_k X^{-0.9\sum_i u_i}
 \frac{R^{2J_0}X^{4v}\log X}{M}
 \ll_k X^{-0.9\sum_i u_i}N^{-1/2}.
\end{equation*}
Indeed the geometric sum costs $O(R^{J_0})$. Each $U_i$ is positive
and monotone in the chosen variable, so that after extracting
$X^{-0.9\sum_i u_i}$ the total variation costs
$O_k((1+X^{4v})\log X)$. We used $J_0=8k$ and $v\leqslant1/(1000k)$.
The constant phase gives the complete mean of the periodic factors
times the average of the powers of the $U_i$, of modulus at most
$X^{-0.9\sum_i u_i}$.

In both cases, fix the denominators before taking the complete mean.
By the Chinese remainder theorem this mean is a product of local
means. We take absolute values at this stage. Since the denominators
are squarefree, prescribing the set of indices at which each prime
occurs determines the tuple. We may therefore drop the upper bounds
on the denominators in estimating the sum of the absolute means.

Write $Q=\operatorname{lcm}_i q_i$, $Q^\flat=\prod_{p\mid Q}p$,
taking every $q_i=1$ in (I), and put
\begin{equation*}
 B_0=\Delta D\prod_{\{(j,e),(j',e')\}}
 |\alpha_{j,e}-\alpha_{j',e'}|,
\end{equation*}
where the product runs over unordered pairs of distinct labels.
All factors are nonzero, since $j/e=j'/e'$ forces $e=e'$ and
$j=j'$. Also $\log B_0\ll_k\lambda^{1/10}$. In the local calculation
$p$ denotes a prime. For $p\nmid B_0$, the coefficients in \eqref{eq:mix-forms}
are units since $h$ is a power of two. The forms $U_i$ are distinct
modulo $p$ and have constant term one.

For $p\nmid Q$ we have to average $\prod_{i\in I}g_p(U_i)$ for
subsets $I$ of the $J_0$ indices. If $p\nmid B_0$ and $|I|=1$,
the mean vanishes. If $|I|\geqslant2$, the mean is $O(p^{-2})$.
Indeed two distinct forms vanish simultaneously with probability
at most $p^{-2}$, as parallel distinct forms have no common zero.
It suffices to use $|g_p(u)|\leqslant1_{p\mid u}+1/(p-1)$ on two factors.
For $p\mid B_0$ and $I\ne\varnothing$ the absolute mean of any one
factor is $O(1/p)$. Summing over the subsets at each $p\nmid Q$
thus gives a bound
\begin{equation}\label{eq:mix-ram}
 \prod_{p\nmid B_0}(1+O_k(p^{-2}))
 \prod_{p\mid B_0}(1+O_k(p^{-1}))
 \ll_k (\log(2\lambda))^{O_k(1)}.
\end{equation}
In the last step we split the prime factors of $B_0$ at
$\log(2B_0)$ and applied Mertens' theorem.

It remains in (II) to consider $p^a\Vert Q$. Leaving aside the
normalizing factors $q_i/\varphi(q_i)$, we use the trivial bound one
if $p\mid B_0$. For $p\nmid B_0$ we claim that the local mean is
$O_k(p^{-1/2})$. This follows from the absolute mean of $g_p$ if
any such factor occurs. Otherwise choose $i_0$ for which the local
conductor is $p^a$, and let $m_r$ be the variable in $U_{i_0}$.

For $a=1$, fix the other three variables. The roots in $m_r$ of
the forms involving $m_r$ are distinct except for a proportion
$O_k(1/p)$ of these triples, since equality of two roots imposes
a nonzero affine equation by \eqref{eq:mix-forms}. For the remaining
triples write the local characters as powers of one generator.
The resulting polynomial has at most $J_0$ distinct roots and the
root from $U_{i_0}$ has multiplicity nonzero modulo $p-1$.
The claim follows by the Weil bound \cite[Theorem~11.23]{IK}.

For $a\geqslant2$ we may restrict to units at every argument with
nontrivial local conductor. Translating $m_r$ by $p^{a-1}t$ leaves
the characters of lower conductor unchanged. For a primitive
character modulo $p^a$ we have
$\chi(1+p^{a-1}v)=\exp(2\pi i cv/p)$ with $c\not\equiv0\bmod p$.
Averaging over $t\bmod p$ therefore gives zero unless
\begin{equation*}
 \sum_{i\in I_r}\frac{c_i\alpha_{j,e}}{U_i}\equiv0\pmod p,
\end{equation*}
where $I_r$ consists of the indices involving $m_r$ with local
conductor $p^a$, and the signs of $c_i$ account for conjugation.
Clearing denominators gives a polynomial of degree at most $J_0-1$.
Modulo $U_{i_0}$ only the term indexed by $i_0$ remains, and it is
nonzero since none of the other forms is proportional to $U_{i_0}$.
Thus the congruence holds with probability $O_k(1/p)$.

There are at most $2^{J_0}$ choices of the subset at each $p\mid Q$,
and $\prod_i q_i/\varphi(q_i)\leqslant(Q^\flat/\varphi(Q^\flat))^{J_0}$.
Combining the preceding estimates with \eqref{eq:mix-ram}, the
sum of the absolute complete means over the denominator tuples is
\begin{equation}\label{eq:mix-rad}
 \ll_k(\log(2\lambda))^{O_k(1)}
 \min\{(Q^\flat)^{1/10},\,B_0^{1/2}(Q^\flat)^{-2/5}\}.
\end{equation}
Indeed $C_k^{\omega(Q)}\ll_k(Q^\flat)^{1/10}$ for fixed $C_k$ and
$\prod_{p\mid Q,\,p\nmid B_0}p^{-1/2}\leqslant B_0^{1/2}(Q^\flat)^{-1/2}$.
The first bound follows on omitting the character sum estimates.

\subsection{The contributions of the denominators and the zeros}

First suppose that no zero occurs. We then have a factor
$G_{<Q_L}-G_w$ in (I) or $M_R-G_w$ in (II). If a denominator
contains a prime $p>w$, summing first over such a prime introduces
a further factor in \eqref{eq:mix-ram} of at most
\begin{equation*}
 \ll_k\sum_{p>w}p^{-2}+\sum_{\substack{p\mid B_0\\p>w}}p^{-1}
 \ll_k(1+\log B_0)/w .
\end{equation*}
Otherwise some denominator in (II) has more than $S$ prime factors.
Multiplying the majorant by $2^{-S}$ times two for each prime in
the union of the denominators changes only the constants in the
Euler factors in \eqref{eq:mix-ram} and gives a saving of $2^{-S}$.

Now suppose that at least one zero occurs in (II). Of the factor
$X^{-0.9\sum_i u_i}$ we reserve $X^{-0.44\sum_i u_i}$ for summing
over the zeros. By \eqref{eq:zero-weight} this costs $O_k(1)$,
also in the error from partial summation. Put $z=\exp(\lambda^{1/5})$.
If $Q^\flat>z$, the second bound in \eqref{eq:mix-rad} saves
$\exp(-c_k\lambda^{1/5})$ since $\log B_0\ll_k\lambda^{1/10}$.

If $Q^\flat\leqslant z$, choose one of the zeros $\rho=1-u_i+i\tau_i$.
Then $\operatorname{rad}(q_i)\leqslant z$. By Iwaniec's zero-free region
as stated in \cite[Section~3.1, (3.1)]{TZ}, apart from a possible
real exceptional zero,
\begin{equation*}
 1-\Re\rho\gg
 \left(\log(2\operatorname{rad}(q_i))+
 (\lambda\log\lambda)^{3/4}\right)^{-1}
 \qquad (|\Im\rho|\leqslant X^{4v}).
\end{equation*}
For conductor one the Vinogradov--Korobov region suffices, or one
may apply \cite[Theorem~1.1]{Khale} to a principal character of
fixed modulus at large heights. A real primitive character has
conductor at most four times its radical. Hence \eqref{eq:scales}
applies to any exceptional zero, since $4z\leqslant Z_0$ for large $N$.
In either case
\begin{equation*}
 X^{-0.46u_i}\ll
 \exp\big(-c\lambda^{1/4}(\log\lambda)^{-3/4}\big),
\end{equation*}
which absorbs the first bound in \eqref{eq:mix-rad} for $Q^\flat\leqslant z$.

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:mixed}]
Since $w=\lambda^{1000(k+1)}$ and $S=\lfloor\sqrt{\lambda}\rfloor$,
the average under the fourth root in \eqref{eq:mixbox} is
$O(\lambda^{-200})$. By \eqref{eq:mixbox} and the errors in
\eqref{eq:mix-trunc} and the two prime approximations
\eqref{eq:leng-clean} and \eqref{eq:power-essential}, the inner
average in \eqref{eq:mix-cs} is $O(\lambda^{-46})$ for $d\ne d'$.
Adding the diagonal contribution, we obtain
\begin{equation*}
 \frac{|\mathcal T(\Lambda_0)-\mathcal T(C_w)|^2}{(MN)^2}
 \ll_k \frac{\lambda^{2k+6}}{|\mathcal D|}+\lambda^{-44}
 \ll_k \lambda^{-10},
\end{equation*}
which proves \eqref{eq:mixed-switch}.
\end{proof}

\subsection{The order of the Gowers norm}

For the $2k+2$ forms in \eqref{eq:mix-cs}, the argument of Gowers
and Wolf \cite{GW} shows why one cannot replace $U^{2k+1}$ by
$U^{2k}$ in a bound valid for arbitrary bounded weights.

\begin{proposition}\label{prop:order}
Let $s\geqslant3$ and let $L_1,\ldots,L_{s+1}$ be affine forms in two
variables over $\F_p$, $p>s$, with nonzero pairwise
nonproportional linear parts. There are functions $f_i$ of modulus
one such that
\begin{equation*}
 \prod_{i=1}^{s+1} f_i(L_i(m,n))=1\quad\text{for all }m,n,\qquad
 \|f_i\|_{U^{s-1}}=
 \big(1-(1-1/p)^{s-2}\big)^{1/2^{s-1}}\quad\text{for every }i.
\end{equation*}
In particular the multilinear average need not tend to zero when
one of the $U^{s-1}$ norms tends to zero.
\end{proposition}

\begin{proof}
Put $\ell_i=L_i-L_i(0,0)$ and $r=s-1$. The space of homogeneous
binary forms of degree $r$ has dimension $s$. Since $p+1>s+1$,
we may choose coordinates in which every $\ell_i$ is a nonzero
multiple of $m+a_i n$. The $a_i$ are distinct and all the binomial
coefficients $\binom rj$ are nonzero modulo $p$. By the Vandermonde
determinant any $s$ of the $\ell_i^r$ are linearly independent.
Hence there is a relation $\sum_i c_i\ell_i^r=0$ with all $c_i\ne0$.
Taking $e_p(a)=\exp(2\pi i a/p)$ and
$f_i(u)=e_p(c_i(u-L_i(0,0))^r)$ gives the first assertion.
By differencing $r$ times,
\begin{equation*}
 \|f_i\|_{U^r}^{2^r}
 =\E_{h_1,\ldots,h_r} e_p((-1)^r r!c_i h_1\cdots h_r)
 =1-(1-1/p)^{r-1},
\end{equation*}
where we averaged first over $h_r$.
\end{proof}

For $k=1$ the two mixed linear parts are $am+bn$ and $a'm+b'n$.
In this case the relation is
\begin{equation*}
 a'b'(am+bn)^2-ab(a'm+b'n)^2
 =(a'b'a^2-ab(a')^2)m^2+(a'b'b^2-ab(b')^2)n^2.
\end{equation*}
Here $ab=a'b'=\Delta^2D$, so we may take conjugate phases on the
two mixed forms. Thus even in this case we need $U^3$ for the
general estimate. In (II) with $\delta=0$ we have
$X=\lceil N\exp(3\lambda^{1/10})\rceil$, and the loss in
\eqref{eq:power-essential} is still $N^{\varepsilon/4+o(1)}$.
This explains the use of a power saving when $h=1$. The proposition
leaves open the possibility of using the arithmetic of the weights
in \eqref{eq:mix-cs}.

\section{The second variable and the lower bound}\label{sec:finish}

We retain the notation of Section~\ref{sec:additive}. Let
$\nu=\kappa$ in (I) and $\nu=1/4$ in (II), so that $3\alpha<\nu$
in either case. By Lemma~\ref{lem:mixed}, with
$b_d(n)=\Lambda_0(1+\Delta dn)$, it remains to obtain a lower bound
for
\begin{equation*}
 \E_d\sum_{m\sim M,n\sim N}
 \Lambda_0(x+1)\Lambda_0(xy+1)\Lambda_0(y+1)
 \prod_{j=1}^k C_w(T_{j,d}).
\end{equation*}
For fixed $m,d,D$ the two prime arguments depending on $n$ are
$1+\Delta^2Dmn$ and $1+\Delta dn$. We shall average over the
prime factors of $D$ to replace the second of these two weights.
We can then sum the first over arithmetic progressions.

\subsection{The choice of the divisors}

Let $K$ be a sufficiently large integer, fixed independently of $N$.
For $1\leqslant i\leqslant K$ put
\begin{equation*}
 b_i=16^{i-1}\lambda^\alpha,\qquad
 \mathcal P_i=(e^{b_i},e^{2b_i}]\cap\PP,\qquad
 V_i=\sum_{p\in\mathcal P_i}\frac1p,\qquad J=\lfloor\lambda^\alpha\rfloor .
\end{equation*}
Thus $V_i\sim\log 2$. Choose the $KJ$ primes
$\mathbf p=(p_{ij})_{i\leqslant K,j\leqslant J}$ independently with
$\Pr(p_{ij}=p)=1/(pV_i)$ for $p\in\mathcal P_i$.
Let $\mathcal G$ denote the event that the primes are distinct.
Since the intervals are disjoint,
\begin{equation}\label{eq:array}
 \Pr(\mathcal G^c)\leqslant\binom J2\sum_{i\leqslant K}\frac1{V_i^2}
     \sum_{p\in\mathcal P_i}\frac1{p^2}
 \ll_K J^2\exp(-\lambda^\alpha)=o(1).
\end{equation}

Choosing one position $j_i$ in each row gives
\begin{equation*}
 D=\prod_{i,j}p_{ij},\qquad d=\prod_{i=1}^Kp_{i,j_i},\qquad
 f=D/d,\qquad x=\Delta fm,\qquad y=\Delta dn.
\end{equation*}
We write $\E_d$ for the uniform average over the $J^K$ choices
of positions, even when some entries coincide. On $\mathcal G$
the $J^K$ divisors are distinct, $D$ is squarefree and
$\log D\ll_K\lambda^{2\alpha}\leqslant\lambda^{3\alpha}$ for large $N$.
Write $T_d=\prod_{j=1}^k T_{j,d}$ and put
\begin{equation*}
 \mathcal S(F)=\E_{\mathbf p}1_{\mathcal G}\,
     \E_d\sum_{m\sim M,n\sim N}
      \Lambda_0(x+1)\Lambda_0(xy+1)F .
\end{equation*}
We shall apply a lower bound sieve to $T_d$. We therefore need the
following estimate with the additional condition $r\mid T_d$.

\begin{lemma}\label{lem:second}
For each fixed $C>0$ we may choose $K$ and $B'$ with
$J^K\geqslant\lambda^{100(k+1)}$ and $B'>1000(k+1)$ such that, on putting
$w'=\lambda^{B'}$ and $E=\Lambda_0-C_{w'}$, we have
\begin{equation}\label{eq:switch2}
 \mathcal S\left(E(y+1)1_{r\mid T_d}\right)
 \ll_{k,C,K,B'} MN\lambda^{-C-5}
 \qquad(1\leqslant r\leqslant\lambda^C).
\end{equation}
\end{lemma}

\begin{proof}
Let $F_0=10(C+10)$, $A=4F_0$ and $t_*=\lceil t_0(A+6)\rceil$ as
in Corollary~\ref{cor:bilinear}. Choose
\begin{equation*}
 B'\geqslant\max\{4A+100,1000(k+1)+1\},\qquad
 \alpha(K-t_*+1)>2F_0,\qquad \alpha K>100(k+1).
\end{equation*}
Since $xy=\Delta^2Dmn$, Cauchy's inequality in $\mathbf p,m,n$ gives
\begin{align}
 \left|\mathcal S\left(E(y+1)1_{r\mid T_d}\right)\right|^2
 &\ll MN\lambda^2\,\E_{\mathbf p}\sum_{m\sim M,n\sim N}
 \left|\E_d\Lambda_0(1+\Delta fm)E(1+\Delta dn)
                        1_{r\mid T_d}\right|^2. \label{eq:second}
\end{align}
We have dropped $1_{\mathcal G}$ on the right, so that the entries
of $\mathbf p$ are still independent.

Expanding the square, let $I$ be the set of rows on which the two
choices of positions differ. The proportion of pairs with $|I|<t_*$
is at most
\begin{equation*}
 J^{-K}\sum_{j<t_*}\binom Kj(J-1)^j\ll_K J^{t_*-1-K}.
\end{equation*}
As the summand is $O(\lambda^4)$, these pairs contribute
$O_K(MN\lambda^{-F_0})$ to the second moment in \eqref{eq:second}.

Fix a pair with $|I|\geqslant t_*$. Let $u$ be the product of the
entries chosen by both assignments and $P,Q$ the respective
products over $I$. Denote the product of all unused entries by $v_0$.
Then
\begin{equation*}
 d_1=Pu,\qquad d_2=Qu,\qquad f_1=Qv_0,\qquad f_2=Pv_0.
\end{equation*}
In particular $P,Q,u,v_0$ depend on disjoint sets of positions.
Fix $Q,v_0,m$ and put $H=\Delta un$. The factors of $T_{d_1}$
and $T_{d_2}$ are respectively
\begin{equation*}
 1+j\Delta Qv_0m+b_j^* PH,\qquad
 1+j\Delta Pv_0m+b_j^* QH,\qquad 1\leqslant j\leqslant k .
\end{equation*}
On fixing $H\equiv a\bmod r$, the product of the two divisibility
indicators is a function $I_a(P)$ of $P$ alone.

For a set of rows $I$ write $\mathcal A_I$ for the products of one
prime from each of these rows, with $\mathcal A_\varnothing=\{1\}$.
Split $P,u$ into dyadic intervals $[R,2R),[U,2U)$, respectively.
The probability of a given pair $P,u$ is $1/(Pu\prod_i V_i)$.
Thus the sum over $n$ and the average over $P,u$ in the given
intervals and residue class equal
\begin{equation}\label{eq:block-end}
 \frac1{RU\prod_i V_i}\sum_{\substack{P\in\mathcal A_I\\ H\geqslant1}}
       \xi_a(P)\gamma_a(H) E(PH+1),
\end{equation}
where
\begin{align*}
 \xi_a(P)&=\frac RP 1_{R\leqslant P<2R} I_a(P)
       \Lambda_0(1+\Delta Qv_0m)\Lambda_0(1+\Delta Pv_0m),\\
 \gamma_a(H)&=1_{H\equiv a\bmod r} E(QH+1)
     \sum_{\substack{u\in\mathcal A_{I^c}\cap[U,2U)\\
              \Delta u\mid H,\ H/(\Delta u)\sim N}}\frac Uu .
\end{align*}
The second prime weight in $\xi_a(P)$ is the factor discussed
after \eqref{eq:introbil}.

We have $|\xi_a|\ll\lambda^2$, $|\gamma_a(H)|\ll\lambda\tau(H)$ and
$\Delta UN<H\leqslant4\Delta UN$. The terms in \eqref{eq:block-end}
with $\tau(H)>\lambda^{2F_0}$ contribute at most
\begin{equation*}
 \ll_{k,K}\frac{\lambda^4}{U}
 \sum_{\substack{H\leqslant4\Delta UN\\ \tau(H)>\lambda^{2F_0}}}\tau(H)
 \ll_{k,K}\frac{\lambda^{4-2F_0}}U
       \sum_{H\leqslant4\Delta UN}\tau(H)^2
 \ll_{k,K}N\lambda^{7-2F_0}.
\end{equation*}
On the remaining terms $|\gamma_a|\ll\lambda^{2F_0+1}$.
Since $PH+1\asymp_k RUN$ and $RU=N^{o(1)}$, we can cover the
support by $O_k(1)$ disjoint intervals $(X,2X]$ with $N\leqslant X\leqslant N^2$.
Applying Corollary~\ref{cor:bilinear} to each interval, we obtain
\begin{equation*}
 \ll_{k,K,B'}\frac{\lambda^{2F_0+3}}{RU}\,RUN\lambda^{-A}
 =N\lambda^{2F_0+3-A}.
\end{equation*}
Summing over the $r$ classes and $O_K(\lambda^2)$ pairs of dyadic
intervals, then averaging in $Q,v_0$ and summing over $m$, we obtain
\begin{equation*}
 \ll MN\big(\lambda^{C+9-2F_0}+\lambda^{C+5+2F_0-A}\big)
 \ll MN\lambda^{-F_0}.
\end{equation*}
The same bound holds after averaging over the pairs of assignments.
Taking square roots in \eqref{eq:second} gives
$O(MN\lambda^{1-F_0/2})$, as required.
\end{proof}

\subsection{The lower bound sieve}

For fixed $m$ we shall exclude the residue classes of $n$ on which
a prime $k+3<p\leqslant w$ divides $T_d$. There are at most $k$ such
classes, and the conditions on $1+xy,1+y$ exclude at most two
classes modulo $p$. We choose the sieve weights independently
of $m$ and $d$.

Let $s_0$ be sufficiently large in terms of $k$. We construct real
weights $|\lambda_r^-|\leqslant1$ supported on squarefree $r\leqslant w^{s_0}$
with prime factors in $(k+3,w]$, satisfying
\begin{align}
 \sum_{r\mid u}\lambda_r^-
 &\leqslant 1_{(u,\prod_{k+3<p\leqslant w}p)=1},\notag\\
 \sum_r\lambda_r^-g(r)&\gg_k\prod_{k+3<p\leqslant w}(1-g(p))
                 \gg_k(\log w)^{-k} \label{eq:sievem}
\end{align}
for every multiplicative $g$ with $0\leqslant g(p)\leqslant k/(p-2)$ on these
primes.

Partition the primes in $(k+3,w]$ into the nonempty sets
\begin{equation*}
 \mathcal B_i=\{p\in\PP:k+3<p\leqslant w,\quad
                        w^{2^{-i-1}}<p\leqslant w^{2^{-i}}\},\qquad i\geqslant0 .
\end{equation*}
Let $h_i$ count the primes in $\mathcal B_i$ dividing $u$ and
let $b$ be a positive integer. By the Bonferroni inequalities,
\begin{equation*}
 0\leqslant U_i-1_{h_i=0}\leqslant V_i',\qquad
 U_i=\sum_{j=0}^{2(b+i)}(-1)^j\binom{h_i}{j},\qquad
 V_i'=\binom{h_i}{2(b+i)+1}.
\end{equation*}
Telescoping the difference of the products and using
$0\leqslant1_{h_i=0}\leqslant U_i$ gives
\begin{equation*}
 \sum_{r\mid u}\lambda_r^- :=
 \prod_i U_i-\sum_i V_i'\prod_{j\ne i}U_j
 \leqslant\prod_i1_{h_i=0}.
\end{equation*}
In the expansion each squarefree $r$ occurs at most once, since
the number of factors from each $\mathcal B_i$ determines the term
in which it occurs. Moreover
\begin{equation*}
 \log r\leqslant (\log w)\sum_{i\geqslant0}(2b+2i+1)2^{-i}
          =(4b+6)\log w.
\end{equation*}
We may therefore take $s_0=4b+6$.

Choose the divisibility events independently with probabilities $g(p)$.
By Mertens' theorem $\sum_{p\in\mathcal B_i} g(p)\leqslant C_k$ and
\begin{equation*}
 \E U_i\geqslant\prod_{p\in\mathcal B_i}(1-g(p))\geqslant c_k>0,\qquad
 \E V_i'\leqslant\frac{C_k^{2(b+i)+1}}{(2(b+i)+1)!}.
\end{equation*}
Taking $b$ large enough that $\sum_i\E V_i'/\E U_i\leqslant1/2$, we obtain
\begin{equation*}
 \sum_r\lambda_r^-g(r)
 =\prod_i\E U_i\left(1-\sum_i\frac{\E V_i'}{\E U_i}\right)
 \geqslant\frac12\prod_{k+3<p\leqslant w}(1-g(p)).
\end{equation*}
Now \eqref{eq:sievem} follows from
$1-k/(p-2)=(1-1/p)^k(1+O_k(p^{-2}))$.

\subsection{Summation over the progressions}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:power}]
Take $C=1000(k+1)s_0$ and choose $K,B'$ as in
Lemma~\ref{lem:second}. Then $w^{s_0}=\lambda^C$.
For each $\mathbf p\in\mathcal G$, apply Lemma~\ref{lem:mixed}
with $b_d(n)=\Lambda_0(1+\Delta dn)$. Since $T_{j,d}\equiv1\bmod\Delta$,
we may apply \eqref{eq:sievem} to $T_d$. By \eqref{eq:switch2} we have
\begin{align}
 &\mathcal S\left(\Lambda_0(y+1)\prod_{j=1}^k\Lambda_0(T_{j,d})\right)
 \notag\\
 &\qquad=\mathcal S\left(\Lambda_0(y+1)\prod_{j=1}^k C_w(T_{j,d})\right)
                      +O(MN\lambda^{-5})\notag\\
 &\qquad\geqslant c_w^k\sum_r\lambda_r^-\,
       \mathcal S\left(\Lambda_0(y+1)1_{r\mid T_d}\right)-O(MN\lambda^{-5})
       \notag\\
 &\qquad\geqslant c_w^k\mathcal S\left(C_{w'}(y+1)
                  \sum_{r\mid T_d}\lambda_r^-\right)
        -O(MN\lambda^{-4}).\label{eq:finalsieve}
\end{align}
Indeed the error from \eqref{eq:switch2} is
$\ll c_w^k\lambda^C MN\lambda^{-C-5}\ll MN\lambda^{-4}$.

Fix $\mathbf p\in\mathcal G$ and an assignment. For each $m\sim M$
put $a=\Delta^2Dm$. We have $1+xy=1+an$. For squarefree $t$
supported on primes in $(k+3,w']$ consider the conditions
\begin{equation}\label{eq:two-congruences}
 t\mid 1+\Delta dn,\qquad r\mid T_d,\qquad l=[t,r].
\end{equation}
For $k+3<p\leqslant w'$ we have $p\nmid\Delta d b_j^*$ since the primes
in the array exceed $w'$ and $h$ is $1$ or a power of two. Thus
\eqref{eq:two-congruences} gives at most $k^{\omega(r)}$ residue
classes $n\equiv n_0\bmod l$, also when $(t,r)>1$.

Write $Y=10\Delta^2DMN$. For $l<N$ a class with
$(1+an_0,al)>1$ contributes nothing since $1+an>al$. For each of
the remaining classes we have
\begin{align}
 \sum_{\substack{n\sim N\\n\equiv n_0\bmod l}}\Lambda_0(1+an)
 &=\sum_{\substack{1+aN<q\leqslant1+2aN\\q\equiv1+an_0\bmod al}}
                           \Lambda_0(q)\notag\\
 &=\frac{aN}{\varphi(al)}+O(E(Y;al)). \label{eq:progression-class}
\end{align}
The ratio of the main term to $aN/\varphi(a)$ is
\begin{equation*}
 \frac{\varphi(a)}{\varphi(al)}
 =\prod_{\substack{p\mid l\\p\mid a}}\frac1p
  \prod_{\substack{p\mid l\\p\nmid a}}\frac1{p-1}.
\end{equation*}
Accordingly, for each $p\leqslant w'$ choose $n\bmod p$ uniformly among
the residues with $p\nmid1+an$, independently for distinct $p$.
Write $\Pr_m$ for this probability and $\mathcal Y$ for the
event that $1+\Delta dn$ is a unit at all these primes. When
$p\leqslant k+3$ neither condition excludes any residue. For $p>k+3$
at most one of the available residues is excluded by $\mathcal Y$.
Consequently
\begin{align*}
 \Pr_m(\mathcal Y)&\geqslant
 \prod_{k+3<p\leqslant w'}\left(1-\frac1{p-1}\right)\gg_k\frac1{\log w'},\\
 g_m(p)&:=\Pr_m(p\mid T_d\,\big|\,\mathcal Y)\leqslant\frac{k}{p-2}
 \quad(k+3<p\leqslant w).
\end{align*}
The residues remain independent after conditioning on $\mathcal Y$.
Extending $g_m$ multiplicatively, we obtain from \eqref{eq:sievem}
\begin{equation}\label{eq:loc}
 c_w^k c_{w'}\sum_r\lambda_r^-\Pr_m(\mathcal Y,\ r\mid T_d)
 =c_w^k c_{w'}\,\Pr_m(\mathcal Y)\sum_r\lambda_r^-g_m(r)
 \gg_k 1 .
\end{equation}

It remains to sum the errors in \eqref{eq:progression-class}.
Truncate inclusion-exclusion for $\mathcal Y$ after
$j_0=2\lceil\log\log N\rceil$ prime factors. For each $r$ the error,
even after multiplication by $1_{r\mid T_d}$, is bounded by the
unsigned sum with $j_0+1$ factors. Its expectation under $\Pr_m$
is at most
\begin{equation*}
 \frac1{(j_0+1)!}
 \left(\sum_{k+3<p\leqslant w'}\frac1{p-1}\right)^{j_0+1}
 \ll_{F,B'}\lambda^{-F}
\end{equation*}
for any fixed $F>0$, by Stirling's formula. For both the truncation
and the error bound, \eqref{eq:two-congruences} gives
\begin{equation*}
 \log l\leqslant (j_0+1)\log w'+C\log\lambda\ll_{B',C}(\log\lambda)^2 .
\end{equation*}
Since $\log D\leqslant\lambda^{3\alpha}$ and $3\alpha<\nu$, we have
\begin{equation}\label{eq:progressionslack}
 \log\frac{\sqrt Y}{al}
 =\tfrac12\log(N/M)-\tfrac12\log D-\log l+O_k(1)
 \geqslant\tfrac14\lambda^\nu .
\end{equation}
Here $\log(N/M)\geqslant\lambda^\kappa$ in (I) and
$\log(N/M)\geqslant\varepsilon\lambda$ in (II).

For fixed $t,r$ the moduli $\Delta^2Dml$ are distinct as $m$ varies.
Applying Lemma~\ref{lem:BV} with $c_1=1/4$, we bound the total error
for this pair, before multiplying by $\Lambda_0(1+x)$, by
\begin{equation*}
 \ll k^{\omega(r)}\sum_{m\sim M}E(Y;\Delta^2Dml)
 \ll k^{\omega(r)}Y\exp(-c\lambda^\nu).
\end{equation*}
There are at most $\exp(O_{B',C}((\log\lambda)^2))$ pairs $t,r$.
As $Y\ll_k DMN$, the sum of these errors, including the weights,
is $O(MN\lambda^{-5})$. Taking $F>C+20$ above and using
$a/\varphi(a)\ll\log(2a)$ for the truncation error, we obtain
\begin{align*}
 &c_w^k\sum_{m\sim M,n\sim N}\Lambda_0(1+x)\Lambda_0(1+an)
                  C_{w'}(1+y)\sum_{r\mid T_d}\lambda_r^-\\
 &\quad=\sum_{m\sim M}\Lambda_0(1+x)\frac{aN}{\varphi(a)}
         c_w^k c_{w'}\sum_r\lambda_r^-\Pr_m(\mathcal Y,\ r\mid T_d)
           +O(MN\lambda^{-5})\\
 &\quad\gg_k N\sum_{m\sim M}\Lambda_0(1+\Delta fm)
\end{align*}
by \eqref{eq:loc}, where $a=\Delta^2Dm$ in each summand. Finally
Lemma~\ref{lem:BV} at $Y=4\Delta fM$ gives
\begin{equation*}
 \sum_{m\sim M}\Lambda_0(1+\Delta fm)
 =\frac{\Delta fM}{\varphi(\Delta f)}
    +O_k(\Delta fM\exp(-c\lambda^\nu))\gg M,
\end{equation*}
since $\log f\leqslant\lambda^{3\alpha}=o(\lambda^\nu)$.

Averaging over the arrays and assignments, we deduce from
\eqref{eq:array} and \eqref{eq:finalsieve} that
\begin{equation*}
 \mathcal S\left(\Lambda_0(y+1)\prod_{j=1}^k\Lambda_0(T_{j,d})\right)
 \gg MN.
\end{equation*}
Fix an array in $\mathcal G$ and an assignment attaining this lower
bound. For this choice $(m,n)\mapsto(\Delta fm,\Delta dn)$ is
injective. The product of the $k+3$ prime weights is
$O_k(\lambda^{k+3})$ and vanishes unless
$\mathcal L_h(x,y)\subseteq\PP-1$. Since $2\Delta D\leqslant V$ in
both ranges, all these pairs lie in \eqref{eq:main}. This proves the
two lower bounds and hence Theorem~\ref{thm:exist}.
\end{proof}

\clearpage
\section{Sharpness of the estimates on a rectangle}\label{sec:obstruct}

For $k=1$, $M=\lfloor N^{1-\varepsilon}\rfloor$ and
$p=N^{1+o(1)}$, Lemma~\ref{lem:rect} gives a factor
$N^{\varepsilon/4+o(1)}$ in the estimate for a single pair
$d\ne d'$ in \eqref{eq:mix-cs}. We first show that even before
applying Cauchy's inequality a loss of $N^{\varepsilon/8-o(1)}$
is necessary if $b_d$ is arbitrary. In
Proposition~\ref{prop:pairsharp} we return to a single pair and
obtain the exponent $\varepsilon/4$. Throughout this section we
do not assume \eqref{eq:pg}.

\subsection{The average over the divisors}

\begin{proposition}\label{prop:block-obstruct}
Take $M=\lfloor N^{1-\varepsilon}\rfloor$, $\alpha=1/50$, $k=1$, $\delta=0$ and
$0<\varepsilon<1/100$ on the sequence
\eqref{eq:scales}. Fix any array in $\mathcal G$ as in
Section~\ref{sec:finish}, with $K$ as in Lemma~\ref{lem:second}.
Let $X=\lceil N\exp(3\lambda^{1/10})\rceil$
and $400X<p<800X$ be prime. Put $F_0=C_w$ on $[1,X]$, extended by
zero to $G=\F_p$. There are functions $0\leqslant F_1\leqslant 2F_0$
and $b_d(n)\in\{0,1\}$ such that
\begin{equation}\label{eq:block-obs}
 \|F_1-F_0\|_{U^3(G)}\leqslant N^{-\varepsilon/8+o(1)},\qquad
 |\mathcal T(F_1)-\mathcal T(F_0)|\gg MN .
\end{equation}
In both occurrences of $\mathcal T$ we take the same weights $b_d$
and the $J^K$ divisors of the fixed array.
\end{proposition}

\begin{proof}
For every assignment we have
\begin{equation}\label{eq:raw}
 \sum_{m\sim M,n\sim N}
   \Lambda_0(1+x)\Lambda_0(1+xy)C_w(1+x+y)\gg MN .
\end{equation}
Indeed, put $a=\Delta^2Dm$ and apply \eqref{eq:sievem} with $k=1$.
Taking $t=1$ in \eqref{eq:two-congruences} leaves only the condition
$r\mid1+x+y$. With the measure $\Pr_m$ of
Section~\ref{sec:finish}, we have
\begin{equation*}
 g_m(p)=\Pr_m(p\mid 1+x+y)\leqslant \frac1{p-1}
 \quad(4<p\leqslant w),\qquad
 c_w\sum_r\lambda_r^-g_m(r)\gg 1.
\end{equation*}
For the moduli $ar$ we still have \eqref{eq:progressionslack} since
$\log(N/M)\geqslant\varepsilon\lambda$. Summing
\eqref{eq:progression-class} over $m$ and applying
Lemma~\ref{lem:BV} as before proves \eqref{eq:raw}.

Now $x\leqslant 2\Delta DM/d$. For fixed $n,d$ the arguments $1+x+y$
therefore lie in a short interval starting at $1+y$. We choose
a random sign which is constant on intervals longer than this one.

Partition $[1,X]$ into consecutive blocks of length
$B=\lceil \Delta DM\lambda^6\rceil$, allowing a shorter last block.
Let $f$ be constant on each block, with independent uniform signs
on different blocks. Set $F_1=F_0(1+f)$ on $[1,X]$ and zero elsewhere.
Write $\mathcal I$ for the partition. In the expansion of
$\E_f\|F_0 f\|_{U^3(G)}^8$ the expectation vanishes unless each
block occurs an even number of times. Any two vertices with distinct
labels are independent and uniform on $G$, since the two linear
forms have rank two. Thus
\begin{equation*}
 \E_f\|F_0 f\|_{U^3(G)}^8
 \leqslant \binom82\,c_w^8\sum_{I\in\mathcal I}\frac{|I|^2}{p^2}
 \leqslant \binom82\,c_w^8\frac{XB}{p^2}
 \leqslant N^{-\varepsilon+o(1)}.
\end{equation*}
Fix signs for which $\|F_0 f\|_{U^3(G)}^8$ is at most this bound.

Write $t_n=1+\Delta dn$. Except when $t_n$ lies within
$2\Delta DM/d$ of a block endpoint, $f(t_n+x)=f(t_n)$ for every
$m$ in the box. For each $d$ the number of exceptional $n$ is
\begin{equation*}
 \ll (1+\Delta dN/B)(1+DM/d^2)\ll N\lambda^{-6}.
\end{equation*}
Indeed the step in $t_n$ is $\Delta d$ and $D=N^{o(1)}$.
The contribution of the exceptions to \eqref{eq:raw} is
$O(MN\lambda^{-6}\lambda^2 c_w)=o(MN)$.
Taking $b_d(n)=f(t_n)$, we obtain
\begin{align*}
 \mathcal T(F_1)-\mathcal T(F_0)
 &=\E_d\sum_{m\sim M,n\sim N}\Lambda_0(1+x)\Lambda_0(1+xy)
        F_0(t_n+x)f(t_n)f(t_n+x)\\
 &=\E_d\sum_{m\sim M,n\sim N}\Lambda_0(1+x)\Lambda_0(1+xy)
        F_0(t_n+x)+o(MN)\gg MN .
\end{align*}
Since $f(t_n)=1_{f(t_n)=1}-1_{f(t_n)=-1}$, one of the two
indicators gives the required lower bound in absolute value.
\end{proof}

To see the effect of averaging over $d$ in \eqref{eq:mix-cs}, put
$E=F_1-F_0$ and
$W_d=\Lambda_0(1+x)b_d(n)E(1+x+y)$. By \eqref{eq:block-obs} and
Cauchy's inequality removing $\Lambda_0(1+xy)$,
\begin{equation*}
 \E_{d,d'}\E_{m,n} W_d\overline{W_{d'}}
   =\E_{m,n}|\E_d W_d|^2\gg\lambda^{-2}.
\end{equation*}
The diagonal contributes $O(\lambda^2c_w^2/J^K)=o(\lambda^{-2})$.
In particular, an estimate for every off-diagonal term which is
linear in one $U^3$ norm and uses the suprema for the other factors
must lose at least $N^{\varepsilon/8-o(1)}$.

\subsection{The best constant for arbitrary directions}

We first estimate the Gowers norm of a polynomial phase chosen
independently on each interval of a partition. We shall need the
same estimate with the weight $F_0$ in the last subsection.

\begin{lemma*}
Let $s\geqslant3$, $G=\F_p$, and partition $G$ into intervals of
consecutive residues of lengths at most $B$. Write $A(t)$ for the
part containing $t$. Independently on each part choose a polynomial
$P_A$ of degree at most $s-2$ over $G$ with independent uniform
coefficients. For any fixed $\kappa\in G^\times$ and $W:G\to\mathbb C$,
\begin{equation}\label{eq:block-moment}
 \E_P\|W(t)e_p(\kappa P_{A(t)}(t))\|_{U^s(G)}^{2^s}
 \ll_s \|W\|_\infty^{2^s}
 \left(\left(\frac Bp\right)^{s-1}+\frac1p\right).
\end{equation}
\end{lemma*}

\begin{proof}
We may suppose $p>2^s$, since otherwise the result is trivial.
For use below we first allow an arbitrary partition and take
polynomials of degree at most $d$, $0\leqslant d\leqslant s-2$. Put
$t_\omega=t+\omega\cdot\mathbf h$ for $\omega\in\{0,1\}^s$.
By character orthogonality a cube contributes zero in expectation
unless for every part $A$ the set $S=\{\omega:t_\omega\in A\}$ satisfies
\begin{equation}\label{eq:walmom}
 \sum_{\omega\in S}(-1)^{|\omega|}(t+\omega\cdot\mathbf h)^r=0
 \quad(0\leqslant r\leqslant d)
\end{equation}
in $G$. There are at most $(d+1)2^{2^s}$ polynomials on the left
as $S$ and $r$ vary. Each nonzero polynomial has $O_s(p^s)$ zeros
in $G^{s+1}$. Apart from $O_s(p^s)$ tuples, \eqref{eq:walmom} must
therefore hold identically for each $S$ occurring in the cube.

For $D\subseteq\{1,\ldots,s\}$ of size $r\leqslant d$, compare coefficients
of $\prod_{i\in D}h_i$ and divide by $r!$ in \eqref{eq:walmom}.
We obtain
\begin{equation*}
 \sum_\omega 1_S(\omega)(-1)^{|\omega|}
                  \prod_{i\in D}\omega_i=0
\end{equation*}
over the integers since the absolute value is at most $2^s<p$.
Replacing the monomial by $\prod_{i\in D}(1-2\omega_i)$, a linear
combination of the same monomials of degree at most $d$, shows that
$1_S$ is orthogonal to the Walsh character indexed by $D^c$.
Thus in the basis of characters $\prod_{i\in E}(1-2\omega_i)$
the indicator has degree at most $s-d-1$.

Taking $d=s-2$, we obtain
\begin{equation*}
 1_S(\omega)=c+\sum_{i=1}^s c_i(1-2\omega_i).
\end{equation*}
The coefficient of $(1-2\omega_i)(1-2\omega_j)$ in
$1_S^2=1_S$ gives $2c_ic_j=0$ for $i\ne j$. Thus a nonconstant
$1_S$ depends on just one coordinate. The vertices either all lie
in one part or split into two complementary faces, since faces
defined by different coordinates intersect.

For a partition into intervals, all edges parallel to at least $s-1$
coordinate axes have both endpoints in the same interval. Hence
$|h_i|_p\leqslant B$ for at least $s-1$ values of $i$. The proportion of
such cubes is $O_s((B/p)^{s-1})$. Adding the $O_s(1/p)$ exceptional
proportion and bounding the weights by $\|W\|_\infty$ proves
\eqref{eq:block-moment}.
\end{proof}

\begin{proposition}\label{prop:sharp}
Let $s\geqslant3$, let $p\geqslant s$ be prime and let $1\leqslant M\leqslant N\leqslant p$.
Denote by $K_s(p;M,N)$ the supremum of $A/\|F\|_{U^s(G)}$ over
all intervals, forms and functions in Lemma~\ref{lem:rect} with
these lengths and $F\ne0$. Then
\begin{equation*}
 K_s(p;M,N)^{2^s}\asymp_s
 \left(\frac pN\right)^s
 \min\left\{\left(\frac pM\right)^{s-1},p\right\}.
\end{equation*}
For $N=p$ the lower bound already holds with the fixed directions
$m,n,n+m,\ldots,n+(s-1)m$ and target $n+m$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:rect} gives the upper bound. For the reverse
inequality it suffices to find a system with $A\gg_s1$ and
\begin{equation}\label{eq:sharp-target}
 \|F\|_{U^s(G)}^{2^s}\ll_s
 \left(\frac Np\right)^s\left(\left(\frac Mp\right)^{s-1}+\frac1p\right).
\end{equation}
We take $I=[1,M]$ and $u=1$. If $s\leqslant p\leqslant2^s$, we can take
the directions in the statement and all the functions equal to one.
Hence we may assume $p>2^s$.

Suppose first that $N\geqslant p/(20s)$. It suffices to obtain a lower
bound for the average over $I\times G$, since this is the mean
of the averages over $I\times J$ as $J$ runs over the translates
of $[1,N]$.
If $20sM\geqslant p$, constant functions suffice. Otherwise partition $G$
into consecutive blocks of length $B=20sM$, allowing a shorter last
block. With the polynomials of \eqref{eq:block-moment}, put
\begin{equation*}
 f_j(t)=e_p\left((-1)^j\binom{s-1}{j}P_{A(t)}(t)\right)
 \quad(0\leqslant j\leqslant s-1).
\end{equation*}
Take $F=f_1$. If $n,n+m,\ldots,n+(s-1)m$ all belong to a block
$A$, then
\begin{equation*}
 \prod_{j=0}^{s-1}f_j(n+jm)
 =e_p\left(\sum_{j=0}^{s-1}(-1)^j\binom{s-1}{j}P_A(n+jm)\right)=1
\end{equation*}
since $\deg P_A\leqslant s-2$. For fixed $m$ at most $(p/B+1)(s-1)M<p/4$
values of $n$ cross a boundary. The real part of the average is
therefore at least $1/2$ for every choice of the polynomials.
By \eqref{eq:block-moment} with $\kappa=-(s-1)$ we may choose them
so that $\|F\|_{U^s}^{2^s}\ll_s(M/p)^{s-1}+p^{-1}$, which gives
\eqref{eq:sharp-target}.

Suppose now that $N<p/(20s)$ and take $J=[1,N]$.
Restricting $F$ to $[1,2N]$ leaves $O_s(N^{s+1})$ cubes.
To obtain the first term in \eqref{eq:sharp-target}, we will
restrict $s-1$ increments to intervals of length $O_s(M)$ and
require $s-2$ increments to be divisible by an integer $C\asymp_s p/N$.
For this purpose put
\begin{equation*}
 C=\left\lfloor\frac{p}{10sN}\right\rfloor,\qquad
 t=n+m,\qquad q_j=jC+1\quad(1\leqslant j\leqslant s-2).
\end{equation*}
Take the forms
\begin{equation*}
 \ell_{-1}=n,\qquad \ell_0=t,\qquad
 \ell_j=q_jt+Cm\quad(1\leqslant j\leqslant s-2),
\end{equation*}
with target $\ell_0$. Set $q_{-1}=q_0=1$. On this rectangle all
$\ell_j$ are positive integers less than $p$, since
$2N((s-2)C+1)+CN<p$. Also $\ell_j\equiv t\bmod C$ for $j\geqslant0$ and
\begin{equation*}
 \frac{\ell_j}{q_j}=n+\alpha_j m,\qquad
 \alpha_{-1}=0,\quad\alpha_0=1,\quad
 \alpha_j=1+\frac C{q_j}\quad(1\leqslant j\leqslant s-2).
\end{equation*} The slopes are distinct
in $G$ since the $q_j$ for $j\geqslant1$ are distinct, $C\ne0$ in $G$,
and $q_j+C<p$. The directions, including $m$, are admissible.

Put $E=\{-1,0,\ldots,s-2\}$ and $E'=E\setminus\{-1\}$. For
$j\in E$ choose nonzero $a_j\in G$, and for $j\in E'$ nonzero
$b_j\in G$, such that
\begin{equation*}
 \sum_{j\in E}a_j Q(n+\alpha_j m)=0,\qquad
 \sum_{j\in E'}b_j P(n+\alpha_j m)=0
\end{equation*}
for all polynomials of degrees $\deg Q\leqslant s-2$, $\deg P\leqslant s-3$.
Indeed the two Vandermonde matrices on the slopes, with rows indexed
by powers from zero through the corresponding degree, each have one
more column than row and all maximal minors nonzero.

Partition the real line into half-open intervals of length $20M$
and write $A(y)$ for the interval containing $y$. With a shift
uniform in $[0,20M)$, the probability of a boundary between the
smallest and largest of the real points $\ell_j/q_j$ is at most
$1/10$, since all are in $[n,n+2M]$. Fix a shift for which at least
$9/10$ of the rectangle has these points in a common interval.
Choose independent uniform polynomials $Q_A$ of degree at most
$s-2$ for the intervals meeting $[0,p]$, and independently choose
uniform polynomials $P_r$ of degree at most $s-3$ for the residues
$r\bmod C$, all over $G$.

For an input with representative $x\in\{0,\ldots,p-1\}$ put
\begin{equation*}
 f_j(x)=e_p\big(a_j Q_{A(x/q_j)}(q_j^{-1}x)\big)
 \begin{cases}
  e_p\big(b_j P_{x\bmod C}(q_j^{-1}x)\big),& j\in E',\\
  1,&j=-1 .
 \end{cases}
\end{equation*}
The quotient $x/q_j$ in the subscript is real, whereas $q_j^{-1}x$
is taken in $G$. Put $F=1_{[1,2N]}f_0$. The polynomials $P_r$ cancel
in $\prod_{j\in E}f_j(\ell_j)$ since $\ell_j\equiv t\bmod C$ for
$j\in E'$. The $Q_A$ cancel whenever the real quotients lie in the
same interval. As $t\in[1,2N]$, we have $A\geqslant9/10-1/10=4/5$ for
every choice of the polynomials.

To estimate the expected norm of $F$ we only need cubes with all
vertices in $[1,2N]$. Lift $t$ to this interval and each $h_i$ to
the difference of the representatives of $t+h_i$ and $t$. Thus
$|h_i|<2N$, and every vertex is represented by the integer
$t+\omega\cdot\mathbf h$ without reduction, since its difference
from the representative has modulus at most $2(s+1)N<p$.
Use \eqref{eq:walmom} for both families, with degrees $s-2$ and
$s-3$ respectively. On these ranges the nonidentity tests have
only $O_s(N^s)$ exceptional tuples in total, by the polynomial root
bound on a grid of side lengths $O(N)$ in $G$.

For a remaining cube with nonzero expected contribution, the
interval partition forces $|h_i|\leqslant20M$ for at least $s-1$ indices
by the face argument above. The indicator of each residue class of
the vertices modulo $C$ has Walsh degree at most two. Hence so does
their linear combination
\begin{equation*}
 e\left(\frac{t+\omega\cdot\mathbf h}{C}\right)
 =e(t/C)\prod_{i=1}^s\big(1+(e(h_i/C)-1)\omega_i\big).
\end{equation*}
The Walsh degree equals the degree in the multilinear monomial
basis, by the invertible substitution $1-2\omega_i$ for $\omega_i$.
The product has degree exactly $\#\{i:C\nmid h_i\}$, so at least
$s-2$ increments are divisible by $C$.

Fix the two sets of constrained indices, of sizes $s-1$ and $s-2$.
For each increment the number of choices divided by $N$ is
$O_s(M/N)$ under the size condition alone, $O(1/C+1/N)$ under
divisibility alone and $O_s(M/(NC)+1/N)$ under both. On multiplying,
every term using a $1/N$ error is $O_s(1/N)$. Summing over the
possible sets and including the exceptional tuples gives
\begin{align*}
 \E_{P,Q}\|F\|_{U^s}^{2^s}
 &\ll_s \left(\frac Np\right)^{s+1}
  \left(\left(\frac MN\right)^{s-1}C^{-(s-2)}+\frac1N\right)\\
 &\ll_s \left(\frac Np\right)^s
  \left(\left(\frac Mp\right)^{s-1}+\frac1p\right),
\end{align*}
since $C\asymp_s p/N$. Hence we can choose the polynomials to
satisfy \eqref{eq:sharp-target}. This completes the proof.
\end{proof}

\subsection{A single pair of divisors}

In the preceding construction we were free to choose the directions.
For $k=1$ we now take the two forms occurring in \eqref{eq:mix-cs}
and retain both prime weights in $m$. We shall use the same real
function at the two mixed arguments.

\begin{proposition}\label{prop:pairsharp}
Under the hypotheses of Proposition~\ref{prop:block-obstruct} with
$K$ as in Lemma~\ref{lem:second}, put $a_d=\Delta D/d$,
$b_d^*=\Delta d$ and $T_d^*=1+a_dm+b_d^*n$. For some $d_1\ne d_2$
there are a real function $F$ with $|F|\leqslant F_0$ and a weight
$0\leqslant g(n)\leqslant1$ such that
\begin{align}
 \|F\|_{U^3(G)}&\leqslant N^{-\varepsilon/4+o(1)},\notag\\
 \E_{m\sim M,n\sim N} g(n)
  \prod_{i=1}^2\Lambda_0(1+a_{d_i}m) F(T_{d_i}^*)
      &\gg\lambda^{-2}. \label{eq:pairsharp}
\end{align}
One may take $F=F_1-F_0$ with $0\leqslant F_1\leqslant 2F_0$.
Consequently the loss $N^{\varepsilon/4+o(1)}$ in a bound linear
in one global $U^3$ norm is optimal up to $N^{o(1)}$ for a uniform
estimate on individual pairs of this type.
\end{proposition}
\begin{proof}
By \eqref{eq:raw}, averaging in $d$ and removing the weight on
$1+xy$ by Cauchy's inequality gives
\begin{equation*}
 \E_{m,n}\left|\E_d
       \Lambda_0(1+a_dm)F_0(T_d^*)\right|^2\gg\lambda^{-2}.
\end{equation*}
On expanding the square the diagonal contributes
$O(\lambda^2c_w^2/J^K)=o(\lambda^{-2})$. We may therefore fix
$d_1\ne d_2$ such that
\begin{equation}\label{eq:pairbase}
 \E_{m\sim M,n\sim N}
   \prod_{i=1}^2\Lambda_0(1+a_{d_i}m)F_0(T_{d_i}^*)\gg\lambda^{-2}.
\end{equation}

Write $a_i=a_{d_i}$, $b_i=b_{d_i}^*$, $z=b_1b_2n$,
$r_1=a_1b_2$ and $r_2=a_2b_1$. Multiplying the two forms by
$b_2$ and $b_1$, respectively, gives the three arguments
\begin{equation*}
 z,\qquad b_2(T_{d_1}^*-1)=z+r_1m,\qquad
 b_1(T_{d_2}^*-1)=z+r_2m
\end{equation*}
with the same coefficient of $n$. Since $r_1/r_2=(d_2/d_1)^2$
over the rationals and $1\leqslant r_1,r_2\leqslant\Delta^2D^2=N^{o(1)}$,
the slopes $0,r_1,r_2$ are distinct in $G$. Put
$\kappa_0=r_1-r_2$, $\kappa_1=r_2$, $\kappa_2=-r_1$.
All three coefficients are nonzero modulo $p$. Every affine
polynomial $P$ satisfies
\begin{equation*}
 \kappa_0P(z)+\kappa_1P(z+r_1m)+\kappa_2P(z+r_2m)=0 .
\end{equation*}

Partition $G$ into blocks of length $B=\lceil20 M\max(r_1,r_2)\rceil$
with the usual last block, and rotate the partition by a uniform
element of $G$. For each fixed $m,n$ the probability that the three
arguments are in the same block is at least $1/2$, by the boundary
count $2M\max(r_1,r_2)(p/B+1)/p$. As in the preceding proof, on each
block $A$ choose an independent uniform affine polynomial $P_A$.
Write $C_i(u)=\Re e_p(\kappa_i P_A(u))$ for $u\in A$. Define
\begin{equation*}
 g(n)=\frac{1+C_0(z)}{2},\qquad
 F(t)=\frac{F_0(t)}2\big(C_1(b_2(t-1))+C_2(b_1(t-1))\big).
\end{equation*}
On expanding the cosines in $g(n)F(T_{d_1}^*)F(T_{d_2}^*)$, all
coefficients are nonnegative. For fixed blocks the expectation of
each phase is zero or one by orthogonality. When the three arguments
lie in $A$, one of the terms is
\begin{equation*}
 \frac{F_0(T_{d_1}^*)F_0(T_{d_2}^*)}{64}
 e_p\big(\kappa_0P_A(z)+\kappa_1P_A(z+r_1m)+\kappa_2P_A(z+r_2m)\big).
\end{equation*}
The phase is one. Averaging also over the rotation gives
\begin{equation*}
 \E\big[g(n)F(T_{d_1}^*)F(T_{d_2}^*)\big]
 \geqslant \frac1{128} F_0(T_{d_1}^*)F_0(T_{d_2}^*).
\end{equation*}
By \eqref{eq:pairbase} the expectation of the average in
\eqref{eq:pairsharp} is $\gg\lambda^{-2}$.

To bound the norm, treat the two exponentials in each cosine separately.
The changes $t\mapsto b_i(t-1)$ are affine bijections of $G$.
The block moment bound \eqref{eq:block-moment} with $s=3$
applies to each exponential and to its conjugate. Indeed the same
moment identities are required, since its coefficient is nonzero,
and the deterministic product of eight $F_0$ weights is bounded by
$c_w^8$. The triangle inequality and convexity therefore give
\begin{equation*}
 \E\|F\|_{U^3}^8\ll c_w^8\big((B/p)^2+p^{-1}\big).
\end{equation*}
Discard outcomes with eighth power greater than
$\lambda^{12} c_w^8((B/p)^2+p^{-1})$. They have probability
$O(\lambda^{-12})$ and cost $o(\lambda^{-2})$ in the expected average
by the bound $O(\lambda^2 c_w^2)$. Some remaining outcome has both
properties in \eqref{eq:pairsharp}, since $B/p=N^{-\varepsilon+o(1)}$.
\end{proof}

In Proposition~\ref{prop:pairsharp} the pair $d_1,d_2$ is fixed
before we choose $F$. The same construction need not work for a
positive proportion of the pairs. For the average over all $d$,
Proposition~\ref{prop:block-obstruct} gives the exponent
$\varepsilon/8$. Both constructions use perturbations of $C_w$.
They give no lower bound for the discrepancy with the
actual difference $\Lambda_0-\FourierWeight{v}$.

\clearpage
\section*{AI use declaration}
OpenAI's ChatGPT was used in developing and writing the mathematical
arguments, in the literature search, and in checking the draft.
Its contributions included the whole-product coefficient estimates
in Sections~\ref{ti:section}--\ref{sec:det}, the choice of scales in
Section~\ref{sec:scales}, the rectangular bound and the two
transfers in Section~\ref{sec:additive}, the averaging and sieving
argument in Section~\ref{sec:finish}, and the sharpness arguments
in Section~\ref{sec:obstruct}. The proofs presented here have not
been formally verified.

\end{document}